\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={On the rank of dynamical units from postcritically finite parameters},
  pdfauthor={Sean Litsey},
  pdfsubject={Arithmetic dynamics},
  pdfkeywords={unicritical polynomial, postcritically finite, Misiurewicz parameter, dynamical units, rank, wild inertia, Artin-Schreier}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}
\newcommand{\PCFs}{\mathcal A}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Rt}{\operatorname{Rt}}
\newcommand{\mm}{\mathcal M}
\newcommand{\Iw}{I_1}
\title[Dynamical units from postcritically finite parameters]{On the rank of dynamical units from\\ postcritically finite parameters}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 19, 2026}

\begin{document}
\begin{abstract}
For $f_c(z)=z^d+c$, let $U_N$ be the group of units in the multiplicative group generated by the differences of postcritically finite parameters whose critical orbit has at most $N$ points.
We show that $d^{2N}\ll_d\operatorname{rank}U_N\le N^2d^{2N}$ for every $d\ge2$ and $N\ge3$.
When $d$ is a prime power the rank has exact order $N^2d^{2N}$, so a positive proportion of the differences are multiplicatively independent.
The proof is local at a prime dividing $d$.
Parameters that are close at this prime form clusters.
An Artin--Schreier computation shows that distinct clusters carry distinct spaces of characters of wild inertia.
A cross-ratio of differences lies at a $p$-adic distance from one that no root of unity attains.
\end{abstract}
\maketitle

\section{Introduction}

Let $d\ge2$ be an integer and write
\[
 f_c(z)=z^d+c,\qquad A_i(c)=f_c^{\,i}(0).
\]
A parameter $c\in\Qbar$ is postcritically finite, or PCF, if the orbit of zero is finite.
Then $A_{m+n}(c)=A_m(c)$ for some $m\ge0$ and $n\ge1$, and the least such $m$ and $n$ are the preperiod and the period.
PCF parameters are algebraic integers, since $A_{m+n}-A_m$ is monic in $c$.
They play the role that singular moduli play on the modular curve, with one sharp difference.
No singular modulus is a unit (Bilu, Habegger and K\"uhne \cite{BHK}), and differences of distinct singular moduli are never units (Li \cite{Li}).
Differences of PCF parameters are often units.
So the dynamical setting carries a large group of units, where the modular one carries none.
This paper asks how large it is.

\subsection{Results}
Let $\PCFs_N$ be the set of PCF parameters whose critical orbit has at most $N$ points.
Let $G_N$ be the multiplicative group generated by $-1$ and all differences $x-y$ with $x\ne y$ in $\PCFs_N$.
Let $U_N$ be the group of algebraic units in $G_N$.
For positive quantities, $f\ll_dg$ means $f\le C_dg$ for a constant $C_d$ that depends only on $d$, and $f\asymp_dg$ means $f\ll_dg\ll_df$.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and $N\ge3$.
\begin{enumerate}
\item[\textup{(a)}] $d^{2N}\ll_d\rk U_N\le N^2d^{2N}$.
\item[\textup{(b)}] If $d$ is a prime power, then $\rk U_N\asymp_dN^2d^{2N}$.
\end{enumerate}
The upper bound holds for $G_N$.
\end{theorem}

Explicit constants are given in Remark~\ref{rem:constants}.
Hence $\rk U_N=d^{2N+O(\log N)}$ for every $d$, and $(\rk U_N)^{1/N}\to d^2$.
The upper bound counts pairs of parameters.
So for a prime power $d$ the theorem says that a positive proportion of the pairwise differences are multiplicatively independent.

\begin{corollary}\label{cor:prop}
Let $d$ be a prime power and $N\ge3$.
There is a constant $c_d>0$, depending only on $d$, such that the number of pairs $\{x,y\}\subset\PCFs_N$ with $x\ne y$ lies between $c_dN^2d^{2N}$ and $N^2d^{2N}$.
At least $c_dN^2d^{2N}$ of these pairs have the following property.
The differences $x-y$ of the chosen pairs are units, and they are multiplicatively independent modulo torsion.
\end{corollary}

The upper bound in Theorem~\ref{thm:main} is trivial, and the theorem should be read with that in mind.
It confirms the naive expectation that nothing unexpected happens.
It gives no index, no regulator and no description of the relations in $U_N$.
It also says nothing about centers.
A center is a parameter for which zero is periodic.
Centers are unramified at every prime dividing $d$, since $A_j'\equiv1\bmod p$ for $p\mid d$.
So inertia at such a prime acts trivially on differences of centers, and the method has no character to detect.
Every independent unit produced here involves a strict preperiodic parameter.
The rank of the group generated by differences of centers, the Gleason units of Buff, Epstein and Koch and of Milnor, is not addressed.
It is a natural open question.

For composite $d$ the lower bound has the right exponential order and misses the factor $N^2$.
Section~\ref{sec:composite} explains what stands in the way.
The proof gives explicit constants, and we do not try to optimize them.

\subsection{Related work}
The unit property is the starting point.
Morton and Silverman \cite[Sections 6 and 7]{MS} studied units from differences of periodic points of one map, and Doyle, Fili and Hyde \cite{DFH} obtained product identities from generalized dynatomic polynomials.
For centers of distinct periods the unit property follows from Poonen's resultant identity in Buff, Epstein and Koch \cite[Lemma 27]{BEK} and from Milnor \cite[Theorem 3.2]{Milnor}.
For strict preperiodic parameters the answer depends on the portrait.
Benedetto and Goksel proved in Part I \cite[Theorem 3.3(1)]{BG} that every positive iterate of the critical point is a unit at a place not dividing $d$.
In Part II \cite{BGII} they study values of Misiurewicz polynomials at Misiurewicz parameters.
They conjecture that for equal preperiods and a smaller period dividing the larger, the Misiurewicz polynomial of the smaller period never takes a unit value at a parameter of the larger period.
This conjecture is open, and is proved in special cases in \cite{BGnonunit}.
Our group $U_N$ takes whatever units occur among all differences, so it does not depend on it.

The local structure of Misiurewicz parameters at a prime dividing $d$ is the subject of two earlier papers.
Goksel \cite{Gok} determined the ideal generated by each entry of the critical orbit above $d$ when $d$ is prime.
Benedetto and Goksel extended this to prime power degree \cite[Theorem 1.4 and Corollary 1.5]{BG}.
They find the valuations of the orbit entries and the ramification index of a Misiurewicz parameter at $p$, using purely local methods.
Lemma~\ref{lem:ppcluster} below is a finer local statement of the same kind.
It gives a normal form for the polynomial whose roots are the parameters near a given reduction, and it makes the Galois action of inertia on these roots computable.
We also treat composite $d$, where no such local description was available.

No rank theorem for groups of dynamical units seems to be known.
The nearest result about the rank of a dynamically defined multiplicative group is due to Ji, Xie and Zhang \cite{JXZ}.
They show that the characteristic exponents of the periodic points of a non-exceptional rational map, which are the logarithms of the absolute values of the multipliers divided by the periods, span an infinite-dimensional $\Q$-vector space.
That answers a question of Levy and Tucker.
It is qualitative and concerns multipliers, not differences of parameters.
In a companion paper \cite{Lit} we show for quadratic polynomials that the differences of any fixed number $k$ of PCF parameters are multiplicatively independent modulo torsion outside a finite computable set.
Here the relations may involve every parameter.

\subsection{The idea}
The results above give units.
They do not give the rank of the group generated by all the differences.
A lower bound for the rank needs many independent units.
Independence normally comes from a large Galois group, and the Galois groups of Misiurewicz polynomials are not known.
The unit property gives neither independence nor a Galois action.
We therefore use the one place where a Galois action can be computed, the inertia group at a prime $p$ dividing $d$.

Fix such a prime.
Parameters that are $p$-adically close form clusters.
To first order a cluster is the root set of $X^q+\lambda(b_1X+b_0)$, where $q$ is a power of $p$, $\lambda=1-\zeta$ for a $p$-power root of unity $\zeta$, and $b_0,b_1$ are units.
After scaling by $t$ with $t^{q-1}=-\lambda b_1$, the differences of the roots form a copy of $\F_q$.
This is the picture of the torsion points of a Lubin--Tate group of level one.
Wild inertia acts on the cluster by translations of $\F_q$, and tame inertia acts through $\F_q^\times$.
Which translations occur is governed by the Artin--Schreier constant $\bar b_0/\bar b_1^{\,q/(q-1)}$.

Here is why wild inertia changes the answer.
Tame inertia is procyclic.
Through tame inertia a cluster gives one cyclic module, and several clusters cannot be told apart.
Wild inertia is a huge pro-$p$ group with many independent characters.
Different clusters carry different spaces of characters, so their contributions to $U_N\otimes\C$ are automatically in direct sum.
This is the idea of the paper.

Two more steps are needed.
For two clusters of different degrees $q$ and $r$, the map $(x,y)\mapsto x-y$ is equivariant on the tensor product of the two augmentation spaces.
The cross-ratio $(x-y)(x'-y')/((x'-y)(x-y'))$ of two points from each cluster lies at distance $1/(q-1)+1/(r-1)$ from one.
No root of unity lies at that distance, so the image is not zero.
It then contains a full orbit of characters under tame inertia.
No $p$-adic logarithm and no transcendence theorem is needed.

\subsection{Plan of the proof}
The lower bound has three layers.
Each one needs more than the one before.

\emph{First layer: $d^{2N}$ for every $d$} (Sections~\ref{sec:clusters} to~\ref{sec:first}).
We take one pair of indices.
For prime power $d$ the clusters sit around centers of period $m$ in characteristic $p$, whose reductions are the trace-zero elements of $\F_{d^m}$.
For composite $d$ the clusters sit around strictly preperiodic reductions of preperiod two, built from a root of unity of order prime to $p$.
Clusters of one degree that share a character space form a class, and the Artin--Schreier computation shows that a class is small.
It gives at most a bounded number of clusters, because an explicit invariant of the cluster is a nonconstant polynomial in the reduction.
Proposition~\ref{prop:weights} then gives a contribution of $\lcm(q-1,r-1)$ for each pair of classes, and the contributions of different pairs add.

\emph{Second layer: more pairs of indices} (Remark~\ref{rem:second}).
For prime power $d$ one sums over about $\varphi(N-1)^2$ pairs of indices that are coprime to $N-1$.
Classes then have bounded size.
This gives the lower bound with a loss of $(\log\log N)^2$, still from Proposition~\ref{prop:weights} alone.

\emph{Third layer: the exact order} (Section~\ref{sec:primepower}).
For the pairs of indices that are not coprime to $N-1$ the classes can be large.
Inside a class all clusters have the same characters, so weights cannot separate them.
Instead we take the vector fixed by tame inertia for each pair of clusters.
A dependence among these vectors becomes a product of cross-ratios.
In a common coordinate this product is $1+L\,(\mathcal R(Z+U)-\mathcal R(Z))$ for a rational function $\mathcal R$ with separate simple poles.
A rational function with separate poles is not constant, so its finite difference has a depth that no root of unity has.
This removes the loss and gives $N^2d^{2N}$.

\subsection{Organization}
Section~\ref{sec:units} proves that the differences we use are units and defines $U_N$.
Section~\ref{sec:clusters} proves the local results on wild inertia.
Section~\ref{sec:weights} turns them into lower bounds for the rank of a pair of clusters.
Section~\ref{sec:param} constructs the clusters of parameters.
Section~\ref{sec:first} proves the first layer.
Section~\ref{sec:primepower} proves the sharp lower bound for prime power $d$.
Section~\ref{sec:proof} proves Theorem~\ref{thm:main}.
Section~\ref{sec:composite} discusses composite $d$.

\section{Portraits and units}\label{sec:units}
Write $A_i(c)=f_c^{\,i}(0)$.
A parameter is PCF if $A_{m+n}=A_m$ for some $m\ge0$ and $n\ge1$.
Its portrait is the least preperiod $m$ together with the exact period $n$ of the cycle.
The orbit has $m+n$ distinct points.
Preperiod one does not occur, since the only preimage of $c$ is zero.
A parameter with preperiod zero is a center.
Write $\mathcal S_{m,n}$ for the set of strict parameters, with $m\ge2$.
A strict parameter carries the label
\[
 \varepsilon(c)=A_{m+n-1}(c)/A_{m-1}(c)\in\mu_d\setminus\{1\}.
\]
The denominator is nonzero, the two $d$-th powers agree, and equality of the two entries would shorten the preperiod.
A superscript on $\mathcal S$ fixes the label.

\begin{lemma}\label{lem:units}
\textup{(a)} Reduction at every finite place preserves the exact critical period of a center.
In particular $x-y$ is a global unit for centers of distinct critical periods.

\textup{(b)} Let $m\ne j$ and $n\ne\ell$.
For every $d$ and for arbitrary labels, every difference $x-y$ with $x\in\mathcal S_{m,n}$ and $y\in\mathcal S_{j,\ell}$ is an algebraic unit.
\end{lemma}

\begin{proof}
(a) The polynomials $A_j$ are monic and integral.
For a center $x$ of period $j$, the reduced period $i_0$ divides $j$.
If $i_0<j$, then $t_0=A_{i_0}(x)\ne0$ has positive valuation.
Since $f_x^{\,i_0}(Z)=t_0+Z^d\widetilde B(Z)$ with integral coefficients, every $A_{ki_0}(x)$, $k\ge1$, has valuation $v(t_0)$ by induction.
This contradicts $A_j(x)=0$.
Distinct periods therefore give different reductions everywhere.

(b) Let $\wp$ be a place above a prime dividing $d$.
Two distinct integral points in one residue class move strictly closer under $f_c$, since the divided difference of $z^d$ reduces to $dz^{d-1}=0$.
Two different points of a cycle therefore cannot have the same reduction.
Otherwise iteration around the cycle contradicts strict contraction.
In particular the exact period survives reduction.

Now let $\wp$ lie away from $d$.
We claim that $A_i$ is a unit at $\wp$ for every $i\ge1$ and every strict parameter.
This is \cite[Theorem 3.3(1)]{BG}.
Here is a direct proof.
Suppose that some iterate reduces to zero, and let $i_1$ be the first positive time at which this happens.
The reduced critical orbit is periodic of period $i_1$, so $f_c$ permutes the reduced orbit points.
The entries $A_{m+n-1}$ and $A_{m-1}$ have indices at least one, and $f_c$ maps both to the same point $A_{m+n}=A_m$.
Hence their reductions are equal.
Now $A_{m+n-1}=\varepsilon A_{m-1}$, and reduction is injective on $\mu_d$, so $\bar\varepsilon\ne1$.
Therefore both entries reduce to zero.
It follows that $i_1\mid m-1$ and $i_1\mid m+n-1$, so $i_1\mid n$.
For every $i\ge1$ we have $A_{ii_1}\equiv A_{i_1}\pmod{A_{i_1}^d}$ in the local ring.
This follows by induction, since $f_c^{\,i_1}(Z)-A_{i_1}$ is divisible by $Z^d$.
Now $A_{i_1}\ne0$ in characteristic zero, by strict preperiodicity.
The ratio of the two entries reduces to one, which contradicts $\bar\varepsilon\ne1$.
Thus all positive entries are units.
The preperiod cannot shorten either, since that would give $A_{m+n-1}\equiv A_{m-1}$.

Suppose that $x\equiv y$ at $\wp$.
Then their reduced critical orbits coincide.
The preperiods would agree if $\wp\nmid d$, and the periods would agree if $\wp\mid d$.
Both are excluded.
Since $x-y$ is an algebraic integer, it is a unit.
\end{proof}

By Lemma~\ref{lem:units}, $U_N$ contains the differences of centers of distinct periods and the differences of strict parameters of distinct preperiods and periods.
Benedetto and Goksel \cite{BG,BGII} and Buff, Epstein and Koch \cite{BEK} show that many further differences are units.
We do not need them.

The set $\PCFs_N$ is stable under $\operatorname{Gal}(\Qbar/\Q)$, because the portrait of a parameter is preserved by conjugation.
So $\operatorname{Gal}(\Qbar/\Q)$ acts on $G_N$ and on $U_N$.
An automorphism of a larger field over $\Q$ that contains $\Qbar$ acts through its restriction to $\Qbar$.
All parameters of $\PCFs_N$ lie in a finite Galois extension $\mathbb L$ of $\Q$.
Hence the action on $U_N\otimes\C$ factors through the finite group $\operatorname{Gal}(\mathbb L/\Q)$.
We write the groups additively when we tensor, and write $[u]$ for the class of $u$ in $U_N\otimes\C$.

\section{Clusters and wild inertia}\label{sec:clusters}
This section is local.
It describes the action of inertia on the roots of one polynomial.
The ideas are classical, and we say which parts are textbook.
Wild inertia is the first ramification group, and the facts about the quotients of the ramification filtration are in Serre \cite[Chapter IV, Section 2]{Serre}.
The description of cyclic extensions of degree $p$ by Artin--Schreier equations, in characteristic zero as well, is in Fesenko and Vostokov \cite[Chapter III, Section 2]{FV}.
The first two parts of Lemma~\ref{lem:action} and the equivariance of the maps below are standard.
Lemma~\ref{lem:normal} is a Newton polygon computation.
The conjugation formula in Lemma~\ref{lem:action}(iv) and Lemma~\ref{lem:V} are routine, and we prove them in the form that we need.
Lemma~\ref{lem:separate} rests on the classical fact that an Artin--Schreier generator whose leading term has valuation prime to $p$ determines the extension.
We prove it for clusters, and the descent argument at the end of the proof is written out in characteristic zero.
The application of these facts to clusters of PCF parameters is new.

\subsection{The setting}
Let $p$ be a prime, let $Q=p^u>1$ be a power of $p$, and let $\zeta$ be a primitive $Q$-th root of unity in a fixed algebraic closure of $\Q_p$.
Put $\lambda=1-\zeta$.
Let $K$ be the maximal unramified extension of $\Q_p(\zeta)$, let $\bar K$ be its algebraic closure, and let $\Bbbk=\overline{\F}_p$ be the residue field of $K$.
Normalize the valuation $v$ by $v(\lambda)=1$.
The polynomial $\Phi_Q(1+X)$ is Eisenstein, so $v(p)=\varphi(Q)\ge1$.
Write $\OO$ for the valuation ring of $\bar K$ and $\mm$ for its maximal ideal.
Its residue field is $\Bbbk$.
Write $I=\operatorname{Gal}(\bar K/K)$.

Since $\Bbbk$ is algebraically closed, three facts hold.
First, $K$ contains all roots of unity of order prime to $p$, and reduction is injective on them.
Second, every element of $I$ acts trivially on $\Bbbk$.
Third, every unit of $K$ has a root of order $e$ in $K$ for every $e$ prime to $p$, by Hensel's lemma.

Let $K^t=\bigcup_{(e,p)=1}K(\lambda^{1/e})$ and $\Iw=\operatorname{Gal}(\bar K/K^t)$.
The value group of $K^t$ is the group of rationals with denominator prime to $p$.
The extension $K(\lambda^{1/e})/K$ is cyclic of degree $e$ by Kummer theory, since $\mu_e\subset K$ and $X^e-\lambda$ is Eisenstein.
So $I/\Iw$ is a limit of finite cyclic groups, hence procyclic.
We fix $T\in I$ whose image generates $I/\Iw$ topologically.
For every $e$ prime to $p$ the element $T$ multiplies $\lambda^{1/e}$ by a primitive $e$-th root of unity.
Its reduction is a primitive $e$-th root of unity in $\Bbbk$.

We call $\Iw$ the wild inertia group.
The elements of $\bar K$ fixed by $\Iw$ are those of $K^t$.

\subsection{The normal form}
We consider a monic polynomial
\begin{equation}\label{eq:F}
 F(X)=X^q+\lambda\sum_{i=0}^{q-1}b_iX^i,\qquad q=p^s>2,\quad b_i\in\OO_K,\quad \bar b_0\bar b_1\ne0 .
\end{equation}
Let $t\in K^t$ satisfy $t^{q-1}=-\lambda b_1$.
Such a $t$ exists in $K(\lambda^{1/(q-1)})$, and it is determined up to a $(q-1)$-st root of unity of $K$.

\begin{lemma}\label{lem:normal}
\textup{(a)} Every root $x$ of $F$ has $v(x)=1/q$.

\textup{(b)} For a root $x$ put $z=x/t$.
Then
\[
 v(z)=-\frac1{q(q-1)},\qquad z^q-z=\frac{b_0}{b_1t}+\eta,\quad \eta\in\OO.
\]

\textup{(c)} For a root $x$ the polynomial $G(Z)=F(x+tZ)/t^q$ lies in $\OO[Z]$ and reduces to $Z^q-Z$.
Consequently $F$ has $q$ distinct roots.
For roots $x,x'$ the element $(x'-x)/t$ is integral with reduction in $\F_q\subset\Bbbk$, and $x'\mapsto\overline{(x'-x)/t}$ is a bijection from the roots onto $\F_q$.
In particular $v(x'-x)=1/(q-1)$ for distinct roots.
\end{lemma}

\begin{proof}
(a) The Newton polygon of $F$ has the vertices $(0,1)$ and $(q,0)$, since $v(\lambda b_i)\ge1$ and $v(\lambda b_0)=1$.
All its slopes are $-1/q$.

(b) Put $x=tz$ in $F(x)=0$ and use $t^q=-\lambda b_1t$.
Dividing by $-\lambda b_1t$ gives
\[
 z^q-z=\frac{b_0}{b_1t}+\sum_{i\ge2}\frac{b_i}{b_1}t^{i-1}z^i .
\]
The term of index $i\ge2$ has valuation at least $i/q-1/(q-1)$, which is positive because $q>2$.
The valuation of $z$ is $1/q-1/(q-1)$.

(c) Since $F(x)=0$ we may subtract and write
\[
 F(x+tZ)=\big((x+tZ)^q-x^q\big)+\lambda\sum_{i\ge1}b_i\big((x+tZ)^i-x^i\big).
\]
The leading term of the first part is $t^qZ^q$.
For $0<k<q$ the coefficient of $Z^k$ in the first part is $\binom qkx^{q-k}t^k$.
Divided by $t^q$ it has valuation at least $v(p)-(q-k)/(q(q-1))\ge v(p)-1/q>0$.
In the second part the term $\lambda b_1tZ$ gives $-Z$ after division by $t^q$.
The other terms are $\lambda b_i\binom ikx^{i-k}t^kZ^k$ with $i\ge k\ge1$ and $i\ge2$.
After division by $t^q$ their valuations are at least $1+(i-k)/q-(q-k)/(q-1)$.
This is at least $(k-1)/(q-1)$ if $k\ge2$, and equals at least $(i-1)/q$ if $k=1$.
Both are positive.
So $G$ is integral and reduces to $Z^q-Z$.
This polynomial has $q$ distinct roots in $\Bbbk$, namely $\F_q$.
By Hensel's lemma $G$ has $q$ roots $Z_\nu\in\OO$ with these reductions, and the roots of $F$ are the numbers $x+tZ_\nu$.
\end{proof}

\subsection{The action}
Fix a root $x_*$ of $F$.
For a root $x$ write $\ell(x)=\overline{(x-x_*)/t}\in\F_q$.
For $\sigma\in I$ put $\omega_\sigma=\overline{\sigma(t)/t}\in\F_q^\times$.
This is a reduction of a $(q-1)$-st root of unity of $K$, since $\sigma(t)^{q-1}=t^{q-1}$.

\begin{lemma}\label{lem:action}
Let $F$ be as in \eqref{eq:F}, and let $\Rt(F)$ be its set of roots.

\textup{(i)} The set $\Rt(F)$ is stable under $I$.
For $\sigma\in I$ and $x\in\Rt(F)$ we have $\ell(\sigma x)=\ell(\sigma x_*)+\omega_\sigma\ell(x)$.

\textup{(ii)} The map $\sigma\mapsto\omega_\sigma$ is a homomorphism of $I$ onto $\F_q^\times$ with $\Iw$ in its kernel.
The image of $T$ generates $\F_q^\times$.

\textup{(iii)} For $\tau\in\Iw$ there is $\delta(\tau)\in\F_q$ with $\ell(\tau x)=\ell(x)+\delta(\tau)$ for all $x\in\Rt(F)$.
The map $\delta:\Iw\to\F_q$ is a surjective homomorphism.

\textup{(iv)} $\delta(\sigma\tau\sigma^{-1})=\omega_\sigma\delta(\tau)$ for $\sigma\in I$ and $\tau\in\Iw$.
\end{lemma}

\begin{proof}
(i) We have $F\in\OO_K[X]$, so $I$ permutes the roots.
For $x\in\Rt(F)$,
\[
 \frac{\sigma x-\sigma x_*}{t}=\sigma\Big(\frac{x-x_*}{t}\Big)\frac{\sigma(t)}{t}.
\]
The element $(x-x_*)/t$ is integral, and $\sigma$ acts trivially on $\Bbbk$.
Reducing gives the formula.

(ii) For $\sigma,\sigma'\in I$ the quotient $\sigma'(t)/t$ is a $(q-1)$-st root of unity, so it lies in $K$ and is fixed by $\sigma$.
Hence $\sigma\sigma'(t)/t=(\sigma(t)/t)(\sigma'(t)/t)$, and $\omega$ is a homomorphism.
Every element of $\Iw$ fixes $t\in K^t$, so $\Iw$ lies in the kernel.
The extension $K(t)/K$ is cyclic of degree $q-1$, because $v(t^{q-1})=1$ and $\mu_{q-1}\subset K$.
Its Galois group is isomorphic to $\mu_{q-1}$ by $\sigma\mapsto\sigma(t)/t$, and reduction maps $\mu_{q-1}$ onto $\F_q^\times$.
Thus $\omega$ is onto.
Since $T$ generates $I/\Iw$ topologically, its image generates the finite quotient $\F_q^\times$.

(iii) For $\tau\in\Iw$ we have $\omega_\tau=1$.
Part (i) gives $\ell(\tau x)=\ell(\tau x_*)+\ell(x)$, so $\delta(\tau)=\ell(\tau x_*)$ works for all $x$.
Applying this twice shows that $\delta$ is a homomorphism.
To see that it is onto, note that $v(x_*)=1/q$ is not in the value group of $K^t$.
So the field $K^t(x_*)$ has ramification index at least $q$ over $K^t$.
Hence $F$ is irreducible over $K^t$, and $\Iw$ acts transitively on $\Rt(F)$.

(iv) Let $x\in\Rt(F)$ and put $x''=\sigma^{-1}x$.
By (iii) and (i),
\[
 \ell(\sigma\tau x'')=\ell(\sigma x_*)+\omega_\sigma\big(\ell(x'')+\delta(\tau)\big),\qquad
 \ell(\sigma x'')=\ell(\sigma x_*)+\omega_\sigma\ell(x'').
\]
Since $\sigma x''=x$, we get $\ell(\sigma\tau\sigma^{-1}x)-\ell(x)=\omega_\sigma\delta(\tau)$.
\end{proof}

By Lemma~\ref{lem:action}(iii) the map $\delta$ does not depend on $x_*$, since $\delta(\tau)=\ell(\tau x)-\ell(x)$ for every root $x$.
It depends on the choice of $t$ only through multiplication by an element of $\F_q^\times$.
Let $V_F\subset\operatorname{Hom}(\Iw,\F_p)$ be the group of characters $\operatorname{Tr}_{\F_q/\F_p}(\beta\,\delta(\cdot))$ with $\beta\in\F_q$.
It does not depend on the choice of $t$.
The group $I$ acts on $\operatorname{Hom}(\Iw,\F_p)$ by $(\sigma\chi)(\tau)=\chi(\sigma^{-1}\tau\sigma)$.
Since $\Tr$ is nondegenerate and $\delta$ is onto, $\beta\mapsto\chi_\beta=\Tr(\beta\delta)$ is an isomorphism of $\F_q$ onto $V_F$.

\begin{lemma}\label{lem:V}
The space $V_F$ has dimension $s=\log_pq$ over $\F_p$.
It is stable under $I$ and simple as an $\F_p[I]$-module.
The nonzero elements form a single orbit of $I$ of size $q-1$, and $T$ permutes them in one cycle.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:action}(iv), $\sigma\chi_\beta=\chi_{\beta\omega_\sigma^{-1}}$.
So $I$ acts on $\F_q$ by multiplication through the surjection $\omega$, and $T$ by multiplication by a generator $g_T=\omega_T$ of $\F_q^\times$.
Since $\F_p[g_T]=\F_q$, the module is simple.
The nonzero elements form one cycle under $T$.
\end{proof}

\subsection{Distinguishing clusters of one degree}
Let $F'$ be a second polynomial as in \eqref{eq:F} with the same $q$, with coefficients $b'_i$.
Put
\[
 \Pi(F)=\bar b_0^{\,q-1}\,\bar b_1^{\,-q}\in\Bbbk^\times .
\]
This is the $(q-1)$-st power of the Artin--Schreier constant $\bar b_0/\bar b_1^{\,q/(q-1)}$.
It is well defined, and it is unchanged if $\bar b_0$ is multiplied by an element of $\F_q^\times$.

\begin{lemma}\label{lem:separate}
If $V_F\cap V_{F'}\ne0$, then $\Pi(F)=\Pi(F')$.
Consequently, if $V_F=V_{F'}$, then $\Pi(F)=\Pi(F')$.
\end{lemma}

\begin{proof}
\emph{Reduction to $b_1=b_1'=1$.}
Since $b_1$ is a unit of $K$ and $q-1$ is prime to $p$, the third fact of Section~3.1 gives $\mu\in\OO_K^\times$ with $\mu^{q-1}=b_1$.
Put $\tilde F(X)=\mu^{-q}F(\mu X)$.
It equals $X^q+\lambda\sum b_i\mu^{i-q}X^i$, so it has the form \eqref{eq:F} with $\tilde b_1=1$ and $\tilde b_0=b_0\mu^{-q}$.
Its roots are the numbers $x/\mu$.
Take $\tilde t=t/\mu$.
Then $\tilde t^{\,q-1}=-\lambda$, and $((x-x_*)/\mu)/\tilde t=(x-x_*)/t$.
Since $\mu\in K$, the groups $I$ and $\Iw$ act on the roots $x/\mu$ as on $x$.
So $\tilde\delta=\delta$ and $V_{\tilde F}=V_F$.
Moreover $\bar{\tilde b}_0^{\,q-1}=\bar b_0^{\,q-1}\bar\mu^{-q(q-1)}=\bar b_0^{\,q-1}\bar b_1^{-q}=\Pi(F)$, because $\bar\mu^{q-1}=\bar b_1$.
The same holds for $F'$.
So we may assume $b_1=b'_1=1$, and then the claim is $\bar b_0^{\,q-1}=\bar b_0'^{\,q-1}$, that is, $\bar b_0/\bar b'_0\in\F_q^\times$.
We prove the contrapositive.
Assume $\bar b_0/\bar b_0'\notin\F_q^\times$.

\emph{The Artin--Schreier elements.}
Fix $t_0\in K^t$ with $t_0^{q-1}=-\lambda$, and use $t=t'=t_0$ for $F$ and $F'$.
Let $x$ be a root of $F$, put $z=x/t_0$, and let $\beta\in\F_q^\times$.
Let $\widehat\beta\in K$ be the $(q-1)$-st root of unity with reduction $\beta$.
Put
\[
 \Omega=\sum_{j=0}^{s-1}(\widehat\beta z)^{p^j}.
\]
The terms have valuation $p^j v(z)$, so $v(\Omega)=-1/(p(q-1))$ by Lemma~\ref{lem:normal}(b).
We claim that
\begin{equation}\label{eq:w1}
 \Omega^p-\Omega=\frac{\widehat\beta b_0}{t_0}+\text{an integral element},
\end{equation}
\begin{equation}\label{eq:w2}
 \overline{\sigma\Omega-\Omega}=\Tr_{\F_q/\F_p}(\beta\delta(\sigma))\qquad(\sigma\in\Iw).
\end{equation}
For \eqref{eq:w1}, the mixed terms of $(\sum a_j)^p$ with $a_j=(\widehat\beta z)^{p^j}$ have valuation at least $v(p)-1/(q-1)>0$.
The pure terms telescope to $(\widehat\beta z)^q-\widehat\beta z=\widehat\beta(z^q-z)$, since $\widehat\beta^q=\widehat\beta$.
Now use Lemma~\ref{lem:normal}(b).
For \eqref{eq:w2}, put $\eta_\sigma=\widehat\beta(\sigma z-z)$, which is integral with reduction $\beta\delta(\sigma)$, since $\sigma$ fixes $t_0$.
Each $(\widehat\beta z+\eta_\sigma)^{p^j}-(\widehat\beta z)^{p^j}$ equals $\eta_\sigma^{p^j}$ plus mixed terms of valuation at least $v(p)-1/(p(q-1))>0$.
Summing over $j$ gives the claim.

\emph{An element of $K^t$ with the wrong valuation.}
Suppose now that the intersection is not zero.
Then there are $\beta,\beta'\in\F_q^\times$ with $\Tr(\beta\delta(\sigma))=\Tr(\beta'\delta'(\sigma))$ for all $\sigma\in\Iw$.
Let $\Omega,\Omega'$ be the elements built from roots $x,x'$ of the two polynomials, and put $W=\Omega-\Omega'$.
By \eqref{eq:w2}, $\sigma W-W$ has positive valuation for every $\sigma\in\Iw$.
By \eqref{eq:w1}, $W^p-W=C+\eta_1$ with $\eta_1$ integral, since the mixed terms of $(\Omega-\Omega')^p$ have valuation at least $v(p)-1/(q-1)>0$.
Here
\[
 C=\frac{\widehat\beta b_0-\widehat\beta'b'_0}{t_0}\in K^t.
\]
The numerator is a unit of $K$ with reduction $\beta\bar b_0-\beta'\bar b_0'$.
This is not zero since $\bar b_0/\bar b_0'\notin\F_q^\times$.
So $v(C)=-1/(q-1)$.

We find $\varrho\in\OO$ with $(W+\varrho)^p-(W+\varrho)=C$.
Expanding gives the equation $\varrho^p-\varrho+\eta_1+m(\varrho)=0$, where $m(\varrho)=\sum_{0<k<p}\binom pkW^{p-k}\varrho^k$ has all coefficients of valuation at least $v(p)-1/(q-1)>0$.
This equation has integral coefficients and reduces to $\varrho^p-\varrho+\bar\eta_1$, which has simple roots.
So Hensel's lemma gives $\varrho$.

\emph{Descent to $K^t$.}
Put $Y=W+\varrho$, so that $Y^p-Y=C$ and $v(Y)\ge-1/(p(q-1))$.
Let $\sigma\in\Iw$ and put $D_\sigma=\sigma Y-Y$.
Every $\sigma\in\Iw$ acts trivially on $\Bbbk$, so $\sigma\varrho-\varrho\in\mm$, and therefore $D_\sigma\in\mm$.
Since $C\in K^t$ we have $(\sigma Y)^p-\sigma Y=C=Y^p-Y$.
Hence
\[
 0=(Y+D_\sigma)^p-(Y+D_\sigma)-(Y^p-Y)=D_\sigma\Big[-1+D_\sigma^{\,p-1}+\sum_{1\le k<p}\binom pkY^{p-k}D_\sigma^{\,k-1}\Big].
\]
Every term in the bracket after $-1$ has positive valuation.
Indeed $D_\sigma\in\mm$, and for $1\le k<p$ the valuation of $\binom pkY^{p-k}D_\sigma^{k-1}$ is at least $v(p)-(p-1)/(p(q-1))>0$.
So the bracket is a unit and $D_\sigma=0$.
Thus $Y$ is fixed by $\Iw$, and $Y\in K^t$.
But $v(C)=-1/(q-1)<0$ forces $v(Y)<0$ and $v(Y^p)=v(C)$, so $v(Y)=-1/(p(q-1))$.
This value has denominator divisible by $p$, so it is not in the value group of $K^t$.
This contradiction proves the lemma.
The second sentence follows because $V_F$ is simple: if $V_F=V_{F'}\ne0$ then the intersection is not zero.
\end{proof}

\section{Cross-ratios and weights}\label{sec:weights}
Now we return to parameters.
Fix a prime $p\mid d$, put $Q=p^{v_p(d)}$, and choose $\zeta$ and $K$ as in Section~\ref{sec:clusters}.
Fix an embedding $\Qbar\hookrightarrow\bar K$.
Then $I$ acts on $\Qbar$ through its restriction, hence on $\PCFs_N$, on $G_N$ and on $U_N\otimes\C$.

\subsection{Roots of unity}
\begin{lemma}\label{lem:roots}
Let $\xi\in\bar K$ be a root of unity other than one.
Then either $v(\xi-1)=0$, or $\xi$ has order $p^i$ with $i\ge1$ and $v(\xi-1)=p^{u-i}$, where $Q=p^u$.
\end{lemma}

\begin{proof}
Write $\xi=\xi_1\xi_2$ with $\xi_1$ of $p$-power order and $\xi_2$ of order prime to $p$.
We have $\xi_1\equiv1$ modulo $\mm$, since $x^{p^i}-1\equiv(x-1)^{p^i}$ modulo $p$.
If $\xi_2\ne1$ then $\xi_2\not\equiv1$ by injectivity of reduction, so $v(\xi-1)=0$.
Otherwise $\xi$ is a primitive $p^i$-th root of unity.
Then the product of $1-\xi^j$ over the primitive $p^i$-th roots equals $p$.
All factors have the same valuation, so $v(\xi-1)=v(p)/\varphi(p^i)=p^{u-i}$.
\end{proof}

\subsection{Clusters}
In this paper a \emph{cluster} is a set $\mathcal X=\theta+\Rt(F)\subset\PCFs_N$ with $\theta\in\OO_K$ and $F$ as in \eqref{eq:F}.
Its \emph{degree} is $q=|\mathcal X|$.
Its space of characters is $V_{\mathcal X}=V_F$.
Since $F\in\OO_K[X]$ and $\theta\in K$, the cluster is stable under $I$.
By Lemma~\ref{lem:normal}(c) any two distinct elements of $\mathcal X$ differ by an element of valuation $1/(q-1)$.
In particular all elements of $\mathcal X$ have the same reduction.

\begin{lemma}\label{lem:direct}
Let $\mathsf E$ be a finite set of clusters.
Then clusters of different degrees have spaces $V_{\mathcal X}$ that are not isomorphic as $I$-modules.
Two spaces $V_{\mathcal X},V_{\mathcal X'}$ of clusters of one degree are either equal or intersect in zero.
For each degree $q$ let $S_q$ be the sum of the spaces $V_{\mathcal X}$ over the clusters $\mathcal X\in\mathsf E$ of degree $q$.
Then the sum $\sum_qS_q$ is direct.
\end{lemma}

\begin{proof}
The dimensions $\log_pq$ differ for different degrees, so the simple modules are not isomorphic.
Two simple submodules are equal or meet in zero.
A sum of simple submodules is semisimple, and its isotypic components for nonisomorphic types are independent.
\end{proof}

\subsection{A cross-ratio}
\begin{lemma}\label{lem:rect}
Let $\mathcal X$ and $\mathcal Y$ be clusters of degrees $q\ne r$, both at least $3$, with different reductions.
Let $x\ne x'$ in $\mathcal X$ and $y\ne y'$ in $\mathcal Y$.
Then the cross-ratio
\[
 H=\frac{(x-y)(x'-y')}{(x'-y)(x-y')}
\]
is a unit with $v(H-1)=1/(q-1)+1/(r-1)$.
It is not a root of unity.
\end{lemma}

\begin{proof}
The four differences are units, since the reductions differ.
Expanding gives
\[
 H-1=\frac{(x-x')(y-y')}{(x'-y)(x-y')},
\]
whose valuation is $1/(q-1)+1/(r-1)$ by Lemma~\ref{lem:normal}(c).
This number is less than one, because $q,r\ge3$ and $q\ne r$.
It is positive, and written in lowest terms its denominator divides $(q-1)(r-1)$, which is prime to $p$.
By Lemma~\ref{lem:roots} the valuation of $\xi-1$ for a root of unity $\xi\ne1$ is zero, or an integer, or $1/p^j$ with $j\ge1$.
The value $1/(q-1)+1/(r-1)$ is none of these.
Also $H\ne1$, since the valuation is finite.
\end{proof}

\subsection{Weights}
Let $\mathcal X$ and $\mathcal Y$ be clusters with $x-y\in U_N$ for all $x\in\mathcal X$ and $y\in\mathcal Y$.
Let $\C[\mathcal X]$ be the permutation module of $\mathcal X$ over $\C$, with basis $e_x$.
Write $\aug(\mathcal X)$ for the subspace of vectors with coefficient sum zero.
A \emph{rectangle} is a tensor $(e_x-e_{x'})\otimes(e_y-e_{y'})$ with $x,x'\in\mathcal X$ and $y,y'\in\mathcal Y$.
The \emph{difference map} is
\[
 \Phi_{\mathcal X,\mathcal Y}:\C[\mathcal X]\otimes\C[\mathcal Y]\to U_N\otimes\C,\qquad e_x\otimes e_y\mapsto[x-y].
\]
It is equivariant for $I$, since $I$ acts on differences by acting on $x$ and $y$.
It sends the rectangle to the class of the cross-ratio $H$ of Lemma~\ref{lem:rect}, written additively.

The group $\Iw$ acts on $\C[\mathcal X]$ through the translations of Lemma~\ref{lem:action}(iii).
Identify $\F_p$-characters with complex characters through a fixed primitive $p$-th root of unity.
The regular representation of $\F_q$ splits into its characters, and the trivial one is the line of constant vectors.
So $\C[\mathcal X]$ is the direct sum of the lines with characters $\chi\in V_{\mathcal X}$, each once, and $\aug(\mathcal X)$ is the sum of the lines with $\chi\ne0$.
A \emph{weight} of a $\C[\Iw]$-module on which $\Iw$ acts through an elementary abelian $p$-group is a character occurring in it.
Let $E_\chi$ be the weight space.
The element $\sigma\in I$ maps $E_\chi$ onto $E_{\sigma\chi}$.

A \emph{class} is a finite set $\mathcal C$ of clusters of one degree $q$ with one common space $V_{\mathcal C}=V_{\mathcal X}$ for all $\mathcal X\in\mathcal C$.
For two classes $\mathcal C,\mathcal C'$ of degrees $q\ne r$ such that $x-y\in U_N$ for all $x$ in a cluster of $\mathcal C$ and $y$ in a cluster of $\mathcal C'$, put
\[
 \mathcal W(\mathcal C,\mathcal C')=\sum_{\mathcal X\in\mathcal C,\,\mathcal Y\in\mathcal C'}\Phi_{\mathcal X,\mathcal Y}\big(\aug(\mathcal X)\otimes\aug(\mathcal Y)\big)\subset U_N\otimes\C.
\]
Put $J=\lcm(q-1,r-1)$.

\begin{proposition}\label{prop:weights}
\textup{(a)} $\mathcal W=\mathcal W(\mathcal C,\mathcal C')$ is stable under $I$, and $\Iw$ acts on it through an elementary abelian $p$-group.
Its weights have the form $\chi+\psi$ with $0\ne\chi\in V_{\mathcal C}$ and $0\ne\psi\in V_{\mathcal C'}$.
The element $T$ permutes the possible weights in orbits of length exactly $J$.

\textup{(b)} $\dim\mathcal W\ge J\cdot\dim\mathcal W^T$, where $\mathcal W^T$ is the subspace fixed by $T$.

\textup{(c)} If $\mathcal W\ne0$, then $\dim\mathcal W\ge J$.
Moreover $\mathcal W\ne0$ if the classes are not empty, all clusters of $\mathcal C$ and $\mathcal C'$ have different reductions, and $q,r\ge3$.

\textup{(d)} Let $\mathsf F$ be a finite set of classes, such that two different classes of one degree have different spaces $V$.
Let $\mathsf R$ be a set of unordered pairs $\{\mathcal C,\mathcal C'\}$ of classes in $\mathsf F$ of different degrees for which $\mathcal W(\mathcal C,\mathcal C')$ is defined.
Then the sum of the spaces $\mathcal W(\mathcal C,\mathcal C')$ over $\mathsf R$ is direct.
\end{proposition}

\begin{proof}
(a) The source $\bigoplus\aug(\mathcal X)\otimes\aug(\mathcal Y)$ is an $I$-module on which $\Iw$ acts through a product of translation groups, which is elementary abelian.
Its weights are $\chi+\psi$ as stated.
The map $\Phi$ is equivariant, so the image has the same properties.
The weight spaces of the image are the images of the weight spaces of the source.
On all of $U_N\otimes\C$ the group $\Iw$ acts through a finite quotient, by Section~\ref{sec:units}.
By Lemma~\ref{lem:direct} we have $V_{\mathcal C}\cap V_{\mathcal C'}=0$, so $\chi+\psi$ determines $\chi$ and $\psi$.
By Lemma~\ref{lem:V} the element $T$ permutes the nonzero elements of $V_{\mathcal C}$ and of $V_{\mathcal C'}$ in cycles of lengths $q-1$ and $r-1$.
So $T^k(\chi+\psi)=\chi+\psi$ if and only if $q-1$ and $r-1$ divide $k$.

(b) Decompose $\mathcal W$ into the spaces $\mathcal W_O=\bigoplus_{\chi\in O}\mathcal W_\chi$ over the $T$-orbits $O$ of weights.
Each $\mathcal W_O$ is $T$-stable, and $T$ maps $\mathcal W_\chi$ isomorphically onto $\mathcal W_{T\chi}$.
So all $J$ weight spaces in $O$ have the same dimension, and $\dim\mathcal W_O=J\dim\mathcal W_{\chi_0}$ for a chosen $\chi_0\in O$.
Let $\mathbf f=\sum_{\chi\in O}\mathbf f_\chi$ be $T$-fixed.
Then $\mathbf f_{T\chi}=T\mathbf f_\chi$.
So $\mathbf f$ is determined by its single component $\mathbf f_{\chi_0}$, even when $T^J$ acts nontrivially on $\mathcal W_{\chi_0}$.
Thus the projection $\mathcal W_O^T\to\mathcal W_{\chi_0}$ is injective, and $\dim\mathcal W_O\ge J\dim\mathcal W_O^T$.
Summing over $O$ gives (b).

(c) If $\mathcal W\ne0$, some weight space is not zero.
Its $T$-orbit has $J$ elements and all have the same dimension.
For the second statement take $x\ne x'$ in a cluster of $\mathcal C$ and $y\ne y'$ in a cluster of $\mathcal C'$.
The image of the rectangle $(e_x-e_{x'})\otimes(e_y-e_{y'})$ is the class of $H$ of Lemma~\ref{lem:rect} in additive notation.
That class is not zero in $U_N\otimes\C$, because $H$ is not torsion.
Here the group $U_N$ may have torsion, and tensoring with $\C$ kills exactly the torsion.

(d) Let $\{\mathcal C_1,\mathcal C_1'\}$ and $\{\mathcal C_2,\mathcal C_2'\}$ be different pairs in $\mathsf R$.
Suppose that they share a weight.
This is $\chi+\psi=\chi_2+\psi_2$ with $\chi\in V_{\mathcal C_1}$, $\psi\in V_{\mathcal C_1'}$, $\chi_2\in V_{\mathcal C_2}$, $\psi_2\in V_{\mathcal C_2'}$, all nonzero.
Directness of $\sum_qS_q$, where $S_q$ is the sum of the spaces of the classes of $\mathsf F$ of degree $q$, shows that the components in each $S_q$ agree.
So the degrees agree, and the component of degree $q$ is a nonzero element of both $V_{\mathcal C_1}$ and the space of the class of degree $q$ in the second pair.
By Lemma~\ref{lem:direct} the two spaces are equal, so the two classes are equal by hypothesis.
The same holds for the other component.
Thus the pairs are equal, a contradiction.
Each space $\mathcal W$ is the sum of its weight spaces.
Eigenspaces of $\Iw$ for different characters are independent in $U_N\otimes\C$.
So spaces with disjoint sets of weights are independent, and the sum of the spaces $\mathcal W$ over $\mathsf R$ is direct.
\end{proof}

\begin{example}\label{ex:d2}
Let $d=2$, $p=2$, $\zeta=-1$ and $\lambda=2$, and take $N=6$.
We exhibit the objects of Sections~\ref{sec:clusters} and~\ref{sec:weights} for clusters of Lemma~\ref{lem:ppcluster} below.

\emph{Clusters of degree $4$.}
In characteristic $2$ we have $A_3(c)=c+c^2+c^4$, whose roots are the trace-zero elements of $\F_8$.
The three roots outside $\F_2$ are the roots $\gamma,\gamma^2,\gamma^4$ of $x^3+x+1$.
Each has exact period $3$.
Take $s=2$, so that $q=4$, and let $\Psi(c)=A_5(c)+A_2(c)$.
Near the lift $\theta_\gamma$ of $\gamma$, the polynomial $\Psi$ has a factor
\[
 F_\gamma(X)=X^4+2(b_3X^3+b_2X^2+b_1X+b_0),\qquad \bar b_1=1,\quad \bar b_0=A_2(\gamma)=\gamma^2+\gamma=\gamma^4.
\]
Its roots give the four parameters of a cluster $\mathcal X_\gamma$ of portrait $(3,3)$, which has $6$ orbit points.
Take $t$ with $t^3=-2b_1$.
The differences of the roots, divided by $t$, reduce to the elements of $\F_4$.
Wild inertia acts on $\mathcal X_\gamma$ by translations through $\delta:\Iw\to\F_4$.
The space $V_{\mathcal X_\gamma}\cong\F_4$ has dimension two, and $T$ permutes its three nonzero characters in one cycle.
The invariant is $\Pi(F_\gamma)=\bar b_0^{\,3}=\gamma^{12}=\gamma^5$.
For $\gamma,\gamma^2,\gamma^4$ it takes the three different values $\gamma^5,\gamma^3,\gamma^6$.
By Lemma~\ref{lem:separate} the three spaces $V_{\mathcal X_\gamma}$ are pairwise different, hence they meet in zero.
Equivalently, the ratio of two constants $\bar b_0$ lies in $\F_8^\times$, and it lies in $\F_4^\times$ only if it is one.

\emph{A cluster of degree $8$.}
The element $1\in\F_2$ has exact period $2$, since $A_2(1)=1+1=0$ and $A_1(1)=1$.
Take $s=3$ and $q=8$.
The same lemma gives a cluster $\mathcal Y$ of portrait $(4,2)$ with $6$ orbit points, with $\bar b_1=1$ and $\bar b_0=A_3(1)=1$.
Its space $V_{\mathcal Y}\cong\F_8$ has dimension three, and $T$ permutes the seven nonzero characters in one cycle.

\emph{A cross-ratio.}
The preperiods $3$ and $4$ differ, and so do the periods $3$ and $2$.
So every difference $x-y$ with $x\in\mathcal X_\gamma$ and $y\in\mathcal Y$ is a unit, by Lemma~\ref{lem:units}(b).
The reductions $\gamma$ and $1$ differ.
For $x\ne x'$ in $\mathcal X_\gamma$ and $y\ne y'$ in $\mathcal Y$ the cross-ratio $H$ has $v(H-1)=1/3+1/7=10/21$.
For $p=2$ and $Q=2$ the roots of unity $\xi\ne1$ have $v(\xi-1)\in\{0,1,1/2,1/4,\dots\}$ by Lemma~\ref{lem:roots}.
So $H$ is not a root of unity.

\emph{The rank.}
For each of the three classes $\{\mathcal X_\gamma\}$ paired with $\{\mathcal Y\}$ we get $\dim\mathcal W\ge J=\lcm(3,7)=21$.
The three spaces are in direct sum by Proposition~\ref{prop:weights}(d).
So $\rk U_6\ge63$ for $d=2$.
\end{example}

\section{Clusters of parameters}\label{sec:param}
We now construct the clusters from parameters.
We keep $p$, $Q$, $\zeta$, $K$ as in Section~\ref{sec:weights}.
We use the following fact repeatedly.
For $c,c'\in\OO$ with $c\equiv c'\bmod\mm$ and $i\ge1$ the quotient
\begin{equation}\label{eq:dq}
 \frac{A_i(c)-A_i(c')}{c-c'}\equiv1\bmod\mm.
\end{equation}
Indeed $A_{i+1}(c)-A_{i+1}(c')=A_i(c)^d-A_i(c')^d+c-c'$, and the divided difference of $z^d$ at two points with the same reduction reduces to $dz^{d-1}=0$.
We also use that in characteristic $p$ we have $A_{i+1}-A_{j+1}=A_i^d-A_j^d$.

\subsection{Prime power degree}
In this subsection $d=Q=p^u$.
In characteristic $p$ we have $A_i(c)=c+c^d+\dots+c^{d^{i-1}}$.
This polynomial is additive, and $A_i'=1$.
A point $\gamma\in\Bbbk$ has \emph{exact period} $m$ if $A_m(\gamma)=0$ and $A_j(\gamma)\ne0$ for $0<j<m$.
Such a $\gamma$ lies in $\F_{d^m}$.
It has a unique lift $\theta\in\OO_K$ with $A_m(\theta)=0$, by Hensel's lemma and $A_m'\equiv1$.
Then $\theta$ is a center of period $m$.
Let $\mathcal E_m$ be the set of $\gamma\in\Bbbk$ of exact period $m$.

\begin{lemma}\label{lem:ppcluster}
Let $d=Q$.
Let $s\ge1$ and $m\ge2$ be integers with $m\nmid s$ and $d^s>2$.
Let $\gamma\in\mathcal E_m$, let $\theta$ be its lift, and put
\[
 \Psi(c)=A_{s+m}(c)-\zeta A_s(c),\qquad X=c-\theta,\qquad D=d^s .
\]
Then $\Psi=F\cdot B$ in $\OO_K[X]$ with $F$ monic of degree $D$, $\bar F=X^D$ and $B(0)$ a unit.
The polynomial $F$ has the form \eqref{eq:F} with $q=D$, $\bar b_1=1$ and $\bar b_0=A_s(\gamma)\ne0$.
Every root of $F$ gives a parameter $c=\theta+x$ in $\mathcal S_{s+1,m}^{\zeta}$ with reduction $\gamma$.
Its critical orbit has $s+m+1$ points.
The set $\theta+\Rt(F)$ is a cluster of degree $D$ in $\PCFs_{s+m+1}$.
\end{lemma}

The valuations of the orbit entries of these parameters, and their ramification over $p$, are determined in Benedetto and Goksel \cite[Theorem 1.4]{BG}.
The lemma gives more: it identifies the polynomial that cuts out the parameters with a given reduction, and its form is what makes the action of inertia computable.

\begin{proof}
\emph{Factorization.}
The polynomial $\Psi$ is monic.
In characteristic $p$,
\[
 \bar\Psi(c)=\sum_{k=s}^{s+m-1}c^{d^k}=A_m(c)^{d^s},
\]
and $A_m(\gamma+X)=A_m(X)$ by additivity and $A_m(\gamma)=0$.
Write $A_m(X)=Xg(X)$, where $g(0)=A_m'(0)=1$.
Then $\bar\Psi(\gamma+X)=X^Dg(X)^D$.
Hensel's lemma gives the factorization with $\bar F=X^D$ and $\bar B=g^D$, so $B(0)\equiv1$.

\emph{The constant coefficient.}
Since $A_m(\theta)=0$ we have $A_{m+j}(\theta)=A_j(\theta)$ for all $j\ge0$.
So $\Psi(\theta)=(1-\zeta)A_s(\theta)=\lambda A_s(\theta)$.
The number $A_s(\theta)$ reduces to $A_s(\gamma)$.
In characteristic $p$ we have $A_{i+j}=A_i+A_j^{d^i}$, so $A_{j+m}(\gamma)=A_j(\gamma)$ and $A_s(\gamma)=A_r(\gamma)$ for the residue $r$ of $s$ modulo $m$.
This is not zero, because $r\ne0$ since $m\nmid s$, and $\gamma$ has exact period $m$.
Hence $v(F(0))=1$ and $F(0)/\lambda$ reduces to $A_s(\gamma)$.

\emph{The linear coefficient.}
From $A_{i+1}'=dA_i^{d-1}A_i'+1$ we get $A_i'\equiv1\bmod p$ for $i\ge1$.
Differentiating $\Psi$ at $\theta$ gives
\[
 \Psi'(\theta)=(1-\zeta)+d\Big(A_{s+m-1}^{d-1}A_{s+m-1}'-\zeta A_{s-1}^{d-1}A_{s-1}'\Big)(\theta).
\]
We have $A_{s+m-1}(\theta)=A_{s-1}(\theta)$.
If $s=1$ both entries are zero.
If $s>1$ the derivatives agree modulo $\lambda$.
Also $\zeta\equiv1$.
So the bracket is divisible by $\lambda$, and $d$ contributes one more factor $\lambda$.
Thus $\Psi'(\theta)\equiv\lambda\bmod\lambda^2$.
Since $\bar B=g^D$ is a $p$-th power, $B'(0)\equiv0\bmod\lambda$.
Now $\Psi'(\theta)=F'(0)B(0)+F(0)B'(0)$ and $v(F(0)B'(0))\ge2$.
Hence $F'(0)\equiv\lambda\bmod\lambda^2$.
Since all lower coefficients of $F$ other than the constant and the linear one are divisible by $\lambda$, because $\bar F=X^D$, $F$ has the form \eqref{eq:F} with $\bar b_1=1$.

\emph{The portrait.}
Let $c$ be a root of $\Psi$ with $c\equiv\theta$.
Then $A_{s+m}(c)=\zeta A_s(c)$, so $A_{s+m+1}(c)=\zeta^dA_s(c)^d+c=A_{s+1}(c)$ since $\zeta^d=1$.
So $c$ is PCF with preperiod at most $s+1$ and period dividing $m$.
The reduction of $c$ is $\gamma$, of exact period $m$.
The eventual period of $c$ therefore is a multiple of $m$ by reduction, so it equals $m$.
Since $A_s(c)$ reduces to $A_s(\gamma)\ne0$ we have $A_{s+m}(c)\ne A_s(c)$.
So the preperiod is exactly $s+1$, the label is $\zeta$, and the orbit has $s+1+m$ points.
\end{proof}

\begin{lemma}\label{lem:count}
Let $d=p^u$ and $m\ge2$.
The set $\mathcal E_m$ has at least $d^{m-1}-\sum_{1\le j\le m/2}d^{j-1}$ elements, and at least $d^{m-1}/2$ elements.
\end{lemma}

\begin{proof}
The roots of $A_m$ in $\Bbbk$ are the elements of $\F_{d^m}$ of trace zero over $\F_d$.
There are $d^{m-1}$ of them, since $A_m'=1$.
Let $\gamma$ be a root, and let $j$ be least with $A_j(\gamma)=0$.
From $A_{i+j}=A_i+A_j^{d^i}$ we get $A_{i+j}(\gamma)=A_i(\gamma)$.
So the zeros of $i\mapsto A_i(\gamma)$ are the multiples of $j$, and $j\mid m$.
If $j<m$ then $j\le m/2$ and $\gamma$ is a root of $A_j$.
There are at most $\sum_{j\le m/2}d^{j-1}$ such roots, which gives the first bound.
For $m=2,3$ only $j=1$ occurs, and one root is removed, which is at most $d^{m-1}/2$.
For $m\ge4$ the sum is less than $d^{m/2}\le d^{m-1}/2$.
\end{proof}

\subsection{Composite degree}
In this subsection $d=Qh$ with $h>1$, $p\nmid h$, and $Q=p^u$.
We assume that $d$ is not a prime power, so $d\ge6$.
Fix an $h$-th root of unity $\xi\in K$ with $\xi\ne1$.
Its reduction $\bar\xi$ is not $1$.
Since $d=Qh$ and $\bar\xi^h=1$ we have $\bar\xi^d=1$ in $\Bbbk$.
In characteristic $p$ write $\Delta_a=A_{a+n}-A_a$ for a given $n$.

\begin{lemma}\label{lem:residues}
Let $n\ge1$.
The polynomial $P_n(c)=A_{n+1}(c)-\bar\xi c\in\Bbbk[c]$ has degree $d^n$ and $d^n$ distinct roots.
Let $\alpha\ne0$ be a root.
Then:
\begin{enumerate}
\item[\textup{(1)}] $A_{j+n}(\alpha)=A_j(\alpha)$ for all $j\ge2$, and $A_{n+1}(\alpha)=\bar\xi\alpha\ne\alpha$;
\item[\textup{(2)}] $A_j(\alpha)\ne0$ for all $j\ge1$;
\item[\textup{(3)}] $\alpha$ has preperiod exactly $2$, and its period $n_0$ divides $n$.
\end{enumerate}
Call $\alpha$ \emph{good} if $n_0=n$.
If $n\ge3$, the number $G_n$ of good roots satisfies $G_n\ge d^n/2$.
\end{lemma}

\begin{proof}
The derivative of $P_n$ is $1-\bar\xi\ne0$, since $A_i'=1$ in characteristic $p$.
So the $d^n$ roots are simple.

(1) We have $A_{n+2}(\alpha)=A_{n+1}(\alpha)^d+\alpha=\bar\xi^d\alpha^d+\alpha=A_2(\alpha)$.
Inductively $A_{j+1+n}=A_{j+n}^d+\alpha=A_j^d+\alpha=A_{j+1}$ for $j\ge2$.
Also $A_{n+1}(\alpha)=\bar\xi\alpha\ne\alpha=A_1(\alpha)$.

(2) Let $j\ge1$ be least with $A_j(\alpha)=0$.
Then $j\ge2$, since $A_1=\alpha\ne0$, and $A_{j+1}(\alpha)=\alpha=A_1(\alpha)$.
So $(A_i(\alpha))_{i\ge1}$ is purely periodic with period $j$.
In particular $A_{1+nj}=A_1$.
By (1), $A_{1+nj}=A_{1+n(j-1)}=\dots=A_{1+n}$, since each step has index at least two.
So $A_{1+n}=A_1$, which contradicts (1).

(3) By (1) the sequence is periodic from index two with period $n$.
Let $n_0$ be the least eventual period, so $n_0\mid n$.
If the preperiod were at most one, then $A_{1+n_0}=A_1$, hence $A_{1+n}=A_1$, which contradicts (1).
Preperiod zero is excluded by (2).

Count.
Suppose $n_0<n$.
Then $A_{n_0+2}(\alpha)=A_2(\alpha)$, that is, $A_{n_0+1}^d=\alpha^d$.
This reads $(A_{n_0+1}^h-\alpha^h)^Q=0$, so $\alpha$ is a root of $\prod_{\omega\in\mu_h(\Bbbk)}(A_{n_0+1}-\omega c)$, a polynomial of degree $hd^{n_0}$.
Hence the number of roots of $P_n$ that are zero or not good is at most
\[
 1+h\sum_{\substack{n_0\mid n\\ n_0<n}}d^{n_0}\le1+h\sum_{i\le n/2}d^i\le1+2hd^{\lfloor n/2\rfloor}\le1+d^{\lfloor n/2\rfloor+1}\le1+d^{n-1},
\]
using $h\le d/2$, and $\lfloor n/2\rfloor+1\le n-1$ for $n\ge3$.
Since $d\ge6$ we have $1+d^{n-1}\le d^n/2$.
So $G_n\ge d^n/2$.
\end{proof}

\begin{lemma}\label{lem:compcluster}
Let $n\ge2$, $a\ge3$, $q=Q^{a-1}$, and let $\alpha$ be good for $n$.
Let $\theta\in\OO_K$ be the lift of $\alpha$ with $A_{n+1}(\theta)=\xi\theta$.
Put
\[
 \Psi(c)=A_{a+n}(c)-\zeta A_a(c),\qquad X=c-\theta.
\]
Then $\Psi=F\cdot B$ in $\OO_K[X]$ with $F$ monic of degree $q$, $\bar F=X^q$ and $B(0)$ a unit.
The polynomial $F$ has the form \eqref{eq:F} with
\[
 \bar b_1=\frac1{L_a(\alpha)},\qquad \bar b_0=\frac{A_a(\alpha)}{L_a(\alpha)},
\]
where $L_a(\alpha)\ne0$ is the leading Taylor coefficient of $\Delta_a$ at $\alpha$.
It is given by $L_2=(c_0\alpha^{h-1})^Q$ with $c_0=(1-\bar\xi)h\bar\xi^{h-1}$, and $L_{k+1}=(hL_kA_k(\alpha)^{h-1})^Q$ for $k\ge2$.
Every root of $F$ gives a parameter $c=\theta+x$ in $\mathcal S^{\zeta}_{a+1,n}$ with reduction $\alpha$.
Its critical orbit has $a+n+1$ points.
Moreover $q\ge4$, and the set $\theta+\Rt(F)$ is a cluster of degree $q$ in $\PCFs_{a+n+1}$.
\end{lemma}

\begin{proof}
Since $\xi^d=1$ we get $A_{n+2}(\theta)=\xi^d\theta^d+\theta=A_2(\theta)$, and hence
\begin{equation}\label{eq:theta}
 A_{j+n}(\theta)=A_j(\theta)\quad\text{for all }j\ge2 .
\end{equation}

\emph{Reduced order.}
We claim that $\Delta_a$ vanishes at $\alpha$ to order exactly $Q^{a-1}$ for $a\ge2$, with leading coefficient $L_a$.
We have $A_{i+1}-A_{j+1}=(A_i^h-A_j^h)^Q$ in characteristic $p$.
For $a=2$,
\[
 \Delta_2=g^Q,\qquad g=A_{n+1}^h-c^h=\prod_{\omega^h=1}(A_{n+1}-\omega c).
\]
At $\alpha$ the factor with $\omega=\bar\xi$ has a simple zero, with derivative $1-\bar\xi$.
Every other factor equals $(\bar\xi-\omega)\alpha\ne0$.
So $g$ has a simple zero, and
\[
 g'(\alpha)=(1-\bar\xi)\prod_{\omega\ne\bar\xi}(\bar\xi-\omega)\,\alpha^{h-1}=(1-\bar\xi)h\bar\xi^{h-1}\alpha^{h-1}=c_0\alpha^{h-1},
\]
because $\prod_{\omega\ne\bar\xi}(\bar\xi-\omega)=(x^h-1)'(\bar\xi)=h\bar\xi^{h-1}$.
Hence $\Delta_2$ has order $Q$ with leading coefficient $L_2=(c_0\alpha^{h-1})^Q$.
For $k\ge2$ we have $\Delta_{k+1}=(\Delta_kS_k)^Q$ with $S_k=\sum_{i<h}A_{k+n}^iA_k^{h-1-i}$.
At $\alpha$ the entries $A_{k+n}(\alpha)=A_k(\alpha)=y$ are equal by Lemma~\ref{lem:residues}(1), and $y\ne0$ by Lemma~\ref{lem:residues}(2).
So $S_k(\alpha)=hy^{h-1}\ne0$.
The order is multiplied by $Q$, and $L_{k+1}=(hL_kA_k(\alpha)^{h-1})^Q$.

\emph{Factorization.}
Since $\bar\zeta=1$ we have $\bar\Psi=\Delta_a$, and $\Psi$ is monic.
So $\bar\Psi(\alpha+X)=X^q\bar B(X)$ with $\bar B(0)=L_a(\alpha)\ne0$.
Hensel's lemma gives $\Psi(\theta+X)=FB$ with $F$ monic of degree $q$, $\bar F=X^q$ and $B(0)$ a unit.
Since $\Delta_a$ and $X^q$ are $Q$-th powers, so is $\bar B$.
Hence $B'(0)\equiv0\bmod\lambda$.

\emph{The constant coefficient.}
By \eqref{eq:theta} with $j=a\ge2$ we have $\Psi(\theta)=(1-\zeta)A_a(\theta)=\lambda A_a(\theta)$.
The number $A_a(\theta)$ is a unit with reduction $A_a(\alpha)\ne0$.
So $v(F(0))=1$, and $F(0)/\lambda$ reduces to $A_a(\alpha)/L_a(\alpha)$.

\emph{The linear coefficient.}
Here $a\ge3$ is used.
From $A_i'\equiv1\bmod p$ for $i\ge1$,
\[
 \Psi'(\theta)=(1-\zeta)+d\Big(A_{a+n-1}^{d-1}A_{a+n-1}'-\zeta A_{a-1}^{d-1}A_{a-1}'\Big)(\theta).
\]
Since $a-1\ge2$, \eqref{eq:theta} gives $A_{a+n-1}(\theta)=A_{a-1}(\theta)$.
The derivatives agree modulo $\lambda$, and $\zeta\equiv1$.
So the bracket is divisible by $\lambda$, and $d$ contributes one more factor $\lambda$.
Thus $\Psi'(\theta)\equiv\lambda\bmod\lambda^2$.
From $\Psi'(\theta)=F'(0)B(0)+F(0)B'(0)$ and $v(F(0)B'(0))\ge2$ we get $F'(0)B(0)\equiv\lambda\bmod\lambda^2$.
So $\bar b_1=1/\bar B(0)=1/L_a(\alpha)$.
All other $b_i$ are integral since $\bar F=X^q$.
For $a=2$ the equality of the two entries at index $a-1=1$ fails, because $A_{n+1}(\theta)=\xi\theta\ne\theta$.
This is why $a\ge3$ is needed.

\emph{The portrait.}
Let $c=\theta+x$ be a root of $F$, so $v(x)=1/q>0$.
Then $A_{a+n}(c)=\zeta A_a(c)$, so $A_{a+n+1}(c)=\zeta^dA_a(c)^d+c=A_{a+1}(c)$.
So $c$ is PCF with preperiod at most $a+1$ and with period $n_c$ dividing $n$.
Reducing $A_{a+1+n_c}(c)=A_{a+1}(c)$ gives $A_{a+1+n_c}(\alpha)=A_{a+1}(\alpha)$, and $a+1\ge2$ lies in the periodic part of the orbit of $\alpha$.
So $n\mid n_c$, and $n_c=n$.
Next $A_{a+n}(c)-A_a(c)=(\zeta-1)A_a(c)\ne0$, since $A_a(c)$ is a unit.
So the preperiod is exactly $a+1$, the label is $\zeta$, and the orbit has $a+n+1$ points.
By Lemma~\ref{lem:normal}(c) the set $\theta+\Rt(F)$ has $q$ elements.
It is a cluster, since $\theta\in K$.
\end{proof}

\begin{lemma}\label{lem:invariant}
In the situation of Lemma~\ref{lem:compcluster} put $\Pi(\alpha)=\Pi(F)$.
Then $\Pi(\alpha)=\Pi_a(\alpha)$ for the polynomial
\[
 \Pi_a(c)=\mathrm{const}_a\cdot A_a(c)^{q-1}\prod_{k=1}^{a-1}A_k(c)^{(h-1)Q^{a-k}}\in\Bbbk[c],
\]
where $\mathrm{const}_a=c_0^{Q^{a-1}}h^{Q+Q^2+\dots+Q^{a-2}}\ne0$.
The polynomial $\Pi_a$ does not depend on $n$, and has degree $q(d^{a-1}-1)\ge1$.
For every $\pi\in\Bbbk$ and every $n$, at most $q(d^{a-1}-1)$ good residues $\alpha$ satisfy $\Pi_a(\alpha)=\pi$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:compcluster}, $\Pi(F)=(A_a/L_a)^{q-1}L_a^{q}=A_a(\alpha)^{q-1}L_a(\alpha)$.
Unrolling the recursion for $L_a$ and using $A_1(\alpha)=\alpha$ gives $L_a(\alpha)=\mathrm{const}_a\prod_{k=1}^{a-1}A_k(\alpha)^{(h-1)Q^{a-k}}$.
The polynomials $A_k$ are monic of degree $d^{k-1}$, and $\mathrm{const}_a\ne0$ because $p\nmid h$ and $\bar\xi\ne0,1$.
Let $l_a$ be the degree of the product in $L_a$.
Then $l_2=(h-1)Q=d-Q$, and $l_{k+1}=Q(l_k+(h-1)d^{k-1})$.
By induction $l_k=d^{k-1}-Q^{k-1}$, since $Q\big(d^{k-1}-Q^{k-1}+(h-1)d^{k-1}\big)=Q(hd^{k-1}-Q^{k-1})=d^k-Q^k$.
So $\deg\Pi_a=(q-1)d^{a-1}+d^{a-1}-q=q(d^{a-1}-1)$.
A polynomial $\Pi_a-\pi$ of this positive degree has at most that many roots.
\end{proof}

\section{\texorpdfstring{The first layer: the order $d^{2N}$ for every $d$}{The first layer: the order d(2N) for every d}}\label{sec:first}
We take one pair of indices and count classes of clusters.
For the clusters of Section~\ref{sec:param} a class has bounded size.

\begin{lemma}\label{lem:classsize}
\textup{(i)} Let $d=p^u$, let $s\ge1$ and $m\ge2$ with $m\nmid s$ and $d^s>2$.
Among the clusters $\mathcal X_\gamma=\theta_\gamma+\Rt(F_\gamma)$ of Lemma~\ref{lem:ppcluster} with $\gamma\in\mathcal E_m$, every class has at most $(d^s-1)d^{s-1}$ members.

\textup{(ii)} Let $d$ be not a prime power, $n\ge2$ and $a\ge3$.
Among the clusters $\mathcal X_\alpha$ of Lemma~\ref{lem:compcluster} with $\alpha$ good for $n$, every class has at most $q(d^{a-1}-1)$ members, where $q=Q^{a-1}$.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:ppcluster}, $\bar b_1=1$ and $\bar b_0=A_s(\gamma)$, so $\Pi(F_\gamma)=A_s(\gamma)^{D-1}$ with $D=d^s$.
By Lemma~\ref{lem:separate} the members of a class have one common value $\pi$ of $A_s(\gamma)^{D-1}$.
The polynomial $A_s(c)^{D-1}-\pi$ has degree $(D-1)d^{s-1}$.
(ii) is Lemma~\ref{lem:invariant} together with Lemma~\ref{lem:separate}.
\end{proof}

Distinct residues give clusters with distinct reductions, so the clusters are disjoint.
The number of classes is therefore at least the number of residues divided by the bound of Lemma~\ref{lem:classsize}.

\begin{theorem}\label{thm:first}
\textup{(A)} Let $d$ be not a prime power, fix a prime $p\mid d$, and let $Q=p^u$ exactly divide $d$.
For $N\ge8$,
\[
 \rk U_N\ge\frac{(Q+1)(Q^3-1)\,d^{2N-9}}{4Q^5(d^2-1)(d^3-1)}\ge\frac{d^{2N-14}}{4Q}\ge\frac{d^{2N-15}}2 .
\]
\textup{(B)} Let $d$ be a prime power.
For $N\ge8$,
\[
 \rk U_N\ge\frac{d^{2N-12}}{4(d-1)}\ge d^{2N-14}.
\]
\textup{(C)} For every $d\ge2$ and $N\ge3$ we have $\rk U_N\ge d^{2N-15}/2$, and $\rk U_N\ge d^{2N-14}$ if $d$ is a prime power.
\end{theorem}

\begin{proof}
(A) Put $a=3$ and $n=N-4$, so that $q=Q^2$, and $b=4$ and $\ell=N-5$, so that $r=Q^3$.
Then $n,\ell\ge3$ and $a,b\ge3$.
Let $\Gamma_a$ be the set of clusters $\mathcal X_\alpha$ of Lemma~\ref{lem:compcluster} for $\alpha$ good for $n$, and $\Gamma_b$ the set of clusters $\mathcal Y_\beta$ for $\beta$ good for $\ell$.
Their orbits have $a+n+1=N$ and $b+\ell+1=N$ points, so they lie in $\PCFs_N$.
By Lemma~\ref{lem:residues}, $|\Gamma_a|\ge d^{N-4}/2$ and $|\Gamma_b|\ge d^{N-5}/2$.

Partition each of $\Gamma_a,\Gamma_b$ into classes by equality of the space $V$.
By Lemma~\ref{lem:direct} two different classes of one degree have different spaces.
By Lemma~\ref{lem:classsize}(ii) a class in $\Gamma_a$ has at most $Q^2(d^2-1)$ members, and a class in $\Gamma_b$ has at most $Q^3(d^3-1)$.
So the numbers of classes satisfy
\[
 \#\mathsf C_a\ge\frac{d^{N-4}}{2Q^2(d^2-1)},\qquad \#\mathsf C_b\ge\frac{d^{N-5}}{2Q^3(d^3-1)} .
\]
We check the hypotheses of Proposition~\ref{prop:weights}.
The preperiods $a+1=4$ and $b+1=5$ differ, and so do the periods $N-4$ and $N-5$.
So every difference $x-y$ with $x$ in $\Gamma_a$ and $y$ in $\Gamma_b$ is a unit by Lemma~\ref{lem:units}(b).
It lies in $U_N$.
The reductions of the two sides have exact periods $N-4$ and $N-5$, so they differ.
The degrees $q=Q^2$ and $r=Q^3$ are different and at least $4$.
Hence for every pair of classes $\mathcal W\ne0$ and $\dim\mathcal W\ge J$ by Proposition~\ref{prop:weights}(c), where $J=\lcm(Q^2-1,Q^3-1)=(Q+1)(Q^3-1)$, since $\gcd(Q^2-1,Q^3-1)=Q-1$.
By Proposition~\ref{prop:weights}(d) the spaces for all pairs of classes are in direct sum.
Therefore
\[
 \rk U_N\ge J\cdot\#\mathsf C_a\cdot\#\mathsf C_b\ge\frac{(Q+1)(Q^3-1)d^{2N-9}}{4Q^5(d^2-1)(d^3-1)}.
\]
Now $(Q+1)(Q^3-1)\ge Q^4$ and $(d^2-1)(d^3-1)<d^5$ give the bound $d^{2N-14}/(4Q)$.
Since $h\ge2$ we have $Q\le d/2$, which gives $d^{2N-15}/2$.

(B) Put $s_1=2$, $s_2=3$, $m_1=N-3$ and $m_2=N-4$.
Then $m_1\ge5$ and $m_2\ge4$, so $m_i>s_i$ and $m_i\nmid s_i$, and $d^{s_i}\ge4>2$.
Let $\Gamma_1$ and $\Gamma_2$ be the sets of clusters of Lemma~\ref{lem:ppcluster} for $\gamma\in\mathcal E_{m_i}$ and $s=s_i$.
Their orbits have $s_i+m_i+1=N$ points.
By Lemma~\ref{lem:count}, $|\Gamma_1|\ge d^{N-4}/2$ and $|\Gamma_2|\ge d^{N-5}/2$.
By Lemma~\ref{lem:classsize}(i) the classes have at most $\delta_2=(d^2-1)d$ and $\delta_3=(d^3-1)d^2$ members.
The preperiods $3,4$ and the periods $N-3,N-4$ differ, so the cross differences are units, and the reductions differ because the centers have different periods.
The degrees are $d^2\ne d^3$, both at least $4$.
As in (A), with $J=\lcm(d^2-1,d^3-1)=(d+1)(d^3-1)$,
\[
 \rk U_N\ge J\cdot\frac{d^{N-4}}{2\delta_2}\cdot\frac{d^{N-5}}{2\delta_3}=\frac{d^{2N-12}}{4(d-1)}.
\]
Since $d^2\ge4(d-1)$, this is at least $d^{2N-14}$.

(C) For $N\ge8$ this follows from (A) and (B), because $d^{2N-14}\ge d^{2N-15}/2$.
For $3\le N\le7$ we have $\rk U_N\ge1$ by Lemma~\ref{lem:small}, and $d^{2N-14}\le1$.
\end{proof}

The proof of Theorem~\ref{thm:first} uses only Lemma~\ref{lem:normal} to Proposition~\ref{prop:weights}, Lemma~\ref{lem:units} and the cluster lemmas.
It does not use any Galois group, any $p$-adic logarithm, or any transcendence input.

\section{The exact order for prime power degree}\label{sec:primepower}
In this section $d=Q=p^u$.
We prove the lower bound of Theorem~\ref{thm:main}(b) in the following form.

\begin{theorem}\label{thm:pp}
Let $d=p^u$ be a prime power and let $N\ge3$.
Then $\rk U_N\ge\kappa_dN^2d^{2N}$, with
\[
 \kappa_d=\min\Big\{10^{-20}d^{-14},\ 2^{-16}d^{-4}(d-1)^{-3}\Big\}.
\]
\end{theorem}

For $3\le N\le10^{10}$ the theorem follows from Theorem~\ref{thm:first}(C), which gives $\rk U_N\ge d^{2N-14}\ge10^{-20}d^{-14}N^2d^{2N}$.
It remains to treat $N\ge10^{10}+1$, and from now on we assume this.
Put $M=N-1\ge10^{10}$.
We write $q=d^a$ and $r=d^b$ for the degrees of clusters on two sides, and use the notation of Section~\ref{sec:clusters} with $p$, $\zeta$, $K$.

The first layer takes one pair of indices, and a class of clusters has bounded size.
Here we take about $N^2$ pairs of indices, and the classes can be large.
The point of this section is to show that the contributions of the pairs add.

\subsection{The choice of portraits}
We use pairs of indices.
For such a pair $(a,b)$ the first side has index $a$ and period $n=M-a$, and the second has index $b$ and period $\ell=M-b$.
A cluster on the first side has portrait $(a+1,n)$ and one on the second side has portrait $(b+1,\ell)$.
Both orbits have $M+1=N$ points.

\begin{lemma}\label{lem:sieve}
Let $M\ge10^{10}$.
There are at least $M^2/1024$ pairs of integers $(a,b)$ with
\[
 M/8<a\le M/4,\qquad M/2<b\le5M/8,\qquad a\text{ even},\ b\text{ odd},
\]
such that, with $n=M-a$ and $\ell=M-b$,
\[
 (a,b)=(n,\ell)=1,\qquad g_a=(a,M)\le M/64,\qquad g_b=(b,M)\le M/64.
\]
\end{lemma}

\begin{proof}
Put $\Delta=M/16$.
Each window has length $2\Delta$.
So it contains at least $\Delta-1$ integers of the required parity, and there are at least $(\Delta-1)^2$ pairs to begin with.

Consider the test $(a,b)=1$.
A common prime divisor must be odd, since $a$ and $b$ have opposite parity.
For an odd prime $j$, the condition $j\mid a$ with $a$ even fixes one class modulo $2j$, so at most $\Delta/j+1$ values of $a$ qualify.
The same holds for $b$.
Hence the pairs with $j\mid(a,b)$ number at most $(\Delta/j+1)^2$.
Since $\sum_{i\ge1}(2i+1)^{-2}<\sum_{i\ge1}1/(4i(i+1))=1/4$, the sum over odd primes $j\le M$ is at most $\Delta^2/4+2\Delta(1+\log M)+M$.
The numbers $n$ and $\ell$ also have opposite parity, and the same count applies to $(n,\ell)=1$ with the classes $a\equiv M$ modulo $j$.
So the two coprimality tests together exclude at most $\Delta^2/2+4\Delta(1+\log M)+2M$ pairs.

Now consider $g_a>M/64$.
Then $g_a$ is a divisor of $M$ larger than $M/64$ that divides $a$.
There are at most $2\sqrt M$ divisors of $M$, and each divisor above $M/64$ has fewer than $64$ multiples in $[1,M]$.
So at most $128\sqrt M$ values of $a$ qualify, and there are at most $\Delta+1$ values of $b$.
The same holds for $g_b>M/64$.
These tests exclude at most $256\sqrt M(\Delta+1)$ pairs.

The last cost is below $0.05\Delta^2$ for $M\ge10^{10}$, since $256\sqrt M(\Delta+1)/\Delta^2=4096(1+16/M)/\sqrt M<0.05$.
The other errors together, including $2\Delta$ from $(\Delta-1)^2$, are below $0.01\Delta^2$, since they are of size $O(\log M/M)\Delta^2$.
Hence at least $(1-0.5-0.05-0.01)\Delta^2>\Delta^2/4=M^2/1024$ pairs remain.
\end{proof}

For a pair as in Lemma~\ref{lem:sieve} we have $a<M/4<n$, so $n\nmid a$.
We have $\ell>3M/8>g_b$, and $(b,\ell)=(b,M)=g_b$, so $\ell\nmid b$.
Also $n\ge3M/4$ and $\ell\ge3M/8$ are large, $a\ne b$, $n\ne\ell$, and $b-a>M/4$.
Moreover $\gcd(d^a-1,d^b-1)=d-1$, since $(a,b)=1$.

\subsection{Residues, representatives and classes}
Let $s$ run over the set of indices occurring in the pairs, and put $m=M-s$.
Each $s$ is either on the first side, in $(M/8,M/4]$, or on the second side, in $(M/2,5M/8]$.
The two ranges are disjoint, so the degree $d^s$ determines $s$.

Let $\mathcal E^*_{m}$ be the set of $\gamma\in\mathcal E_m$ that lie outside $\F_d$.
The group $\F_d^\times$ acts on $\mathcal E^*_m$ by multiplication, because $A_j(\iota\gamma)=\iota A_j(\gamma)$ for $\iota\in\F_d$.
The action is free.
Choose once and for all one representative from each orbit, and call the set of representatives $\Gamma_s$.
This choice depends only on the index $s$.

\begin{lemma}\label{lem:reps}
For $m\ge8$ we have $|\Gamma_s|\ge d^{m-1}/(2(d-1))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:count}, $|\mathcal E_m|\ge d^{m-1}-\sum_{j\le m/2}d^{j-1}$.
Removing also the $d$ elements of $\F_d$, the number of elements of $\mathcal E^*_m$ is at least $d^{m-1}-\sum_{j\le m/2}d^{j-1}-d$.
Since $\sum_{j\le m/2}d^{j-1}+d\le d^{m/2}+d\le2d^{m/2}\le d^{m-1}/2$ for $m\ge8$, this is at least $d^{m-1}/2$.
The orbits have size $d-1$.
\end{proof}

For $\gamma\in\Gamma_s$ the integers $s$ and $m$ satisfy the hypotheses of Lemma~\ref{lem:ppcluster}: $m\nmid s$ was checked above, and $d^s>2$.
Write $\theta_\gamma$ for the lift of $\gamma$, $F_\gamma$ for the polynomial of Lemma~\ref{lem:ppcluster}, and
\[
 \mathcal X_\gamma=\theta_\gamma+\Rt(F_\gamma)
\]
for the cluster.
It has degree $D=d^s$, and $b_0$-residue $C_\gamma=A_s(\gamma)\ne0$.
Group the clusters $\mathcal X_\gamma$ with $\gamma\in\Gamma_s$ into \emph{classes} by equality of $V_{\mathcal X_\gamma}$.
Here the classes can be large.

\begin{lemma}\label{lem:groupsize}
Let $g=(s,m)$.
A class of $\Gamma_s$ with reference element $\gamma_0$ satisfies
\[
 c_\gamma=C_\gamma/C_{\gamma_0}\in\F_{d^g}^\times\qquad\text{for every member }\gamma,
\]
and has fewer than $d^{2g}$ members.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:separate}, $C_\gamma^{D-1}=C_{\gamma_0}^{D-1}$, so the ratio lies in $\F_D^\times$.
It lies in $\F_{d^m}^\times$ because $\gamma,\gamma_0\in\F_{d^m}$.
The intersection $\F_{d^s}\cap\F_{d^m}$ is $\F_{d^g}$.
So there are at most $d^g-1$ possible values of $C_\gamma$.
For a given value the elements $\gamma$ form a coset of the kernel of the additive map $A_s$ on $\F_{d^m}$.
This kernel is contained in $\F_{d^g}$, since $A_s(x)^d-A_s(x)=x^{d^s}-x$ shows that $x\in\F_{d^s}$ if $A_s(x)=0$.
So the class has fewer than $(d^g-1)d^g$ members.
\end{proof}

\begin{remark}\label{rem:second}
The second layer of the proof is now visible.
Take pairs of indices $(a,b)$ with $M/8<a\le M/4$ and $M/2<b\le5M/8$, without the parity condition of Lemma~\ref{lem:sieve}, and with $(a,M)=(b,M)=(a,b)=1$.
Then $g=1$ for both indices, and every class has fewer than $d^2$ members.
The argument of Theorem~\ref{thm:first}(B) applies to each such pair, with $a,b$ in place of $2,3$.
Each pair contributes at least $d^{2N}/d^{O(1)}$ by Proposition~\ref{prop:weights}(c), and the spaces for all pairs are in direct sum by Proposition~\ref{prop:weights}(d).
There are $\gg\varphi(M)^2$ such pairs.
To see this, let $A$ and $B$ be the sets of integers prime to $M$ in the two windows, which have length $L=M/8$.
Put $\rho=\varphi(M)/M$ and $E=2^{\omega(M)}$, where $\omega(M)$ is the number of prime divisors of $M$.
Inclusion--exclusion over the divisors of $M$ shows that an interval of length $\ell$ contains $\ell\rho+O(E)$ integers prime to $M$.
For a prime $j\nmid M$ the integers $a\in A$ with $j\mid a$ are the numbers $ja'$ with $a'$ prime to $M$ in an interval of length $L/j$.
So there are at most $L\rho/j+E$ of them, and the same holds in $B$.
A prime $j\mid M$ divides no element of $A$ or $B$.
Put $y=100\rho^{-2}$.
The pairs in $A\times B$ with a common prime factor number at most
\[
 \sum_{j\le y}\Big(\frac{L\rho}j+E\Big)^2+\sum_{j>y}\Big(\frac Lj+1\Big)^2
 \le L^2\rho^2\sum_j\frac1{j^2}+\frac{4L^2}y+O\big(LE\rho\log y+yE^2+M\big),
\]
where $j$ runs over primes.
Since $\sum_j j^{-2}<0.46$ and $4L^2/y=0.04L^2\rho^2$, this is less than $0.51\,L^2\rho^2$ once $M$ is large.
Indeed $E=M^{o(1)}$ and $\rho^{-1}\ll\log\log M$, so the error is $o(L^2\rho^2)$.
Also $|A||B|=L^2\rho^2(1+o(1))$.
Hence at least $L^2\rho^2/3=\varphi(M)^2/192$ pairs have $(a,b)=1$.
Therefore Proposition~\ref{prop:weights} alone gives $\rk U_N\gg_d\varphi(M)^2d^{2N}$, which is $\gg N^2d^{2N}/(\log\log N)^2$.
The multiplicity argument below removes the loss.
It is needed for the pairs with $g_a,g_b>1$, whose classes can have up to $d^{2g}$ members.
\end{remark}

\subsection{A common coordinate}
\emph{Idea.}
Inside a class all clusters have the same characters, so weights cannot separate them.
Instead we take, for each pair of clusters, the vector fixed by tame inertia, and prove that these vectors are independent.
For this we expand a product of cross-ratios to first order in a common coordinate on the class.
The coordinate lets us compare the points of different clusters in the class.
In the next subsection a rational function with disjoint poles appears, and its finite difference has a depth that no root of unity has.

Fix $s$ and a class of $\Gamma_s$, with reference element $\gamma_0$.
Let $D=d^s$.
Let $T\in I$ be as in Section~\ref{sec:clusters}.
By Lemma~\ref{lem:action}, $T$ acts on each cluster $\mathcal X_\gamma$ by an affine map of $\F_D$ whose multiplier generates $\F_D^\times$.
Since $D>2$ the multiplier is not one.
So there is a unique root of $F_\gamma$ fixed by $T$.
Write $x_\gamma=\theta_\gamma+X$ for the corresponding parameter, with $X$ that root, and put
\[
 Z_\gamma=A_s(x_\gamma)-A_s(\theta_\gamma),\qquad Z=Z_{\gamma_0}.
\]
These are fixed by $T$.
By \eqref{eq:dq}, $Z_\gamma=X\cdot(1+\text{element of }\mm)$, so $v(Z_\gamma)=1/D$.
Moreover $v(Z_\gamma-X)\ge d/D$, because the reduction of $A_s(\theta+X)-A_s(\theta)$ as a polynomial in $X$ is $X+X^d+\dots+X^{d^{s-1}}$.

Let $\widehat c_\gamma\in K$ be the Teichm\"uller lift of $c_\gamma\in\F_D^\times$.
Write $\OO_\nu$ for the ring $\OO/\{v\ge\nu\}$.
It contains $\Bbbk$, because $\lambda$ has valuation at least $\nu$ whenever $\nu\le1$.

\begin{lemma}\label{lem:coord}
With the notation above,
\begin{align}
 &v\big(Z_\gamma^D+\lambda(Z_\gamma+A_s(\theta_\gamma))\big)\ge1+\frac1d,\label{eq:c1}\\
 &v\big(Z_\gamma-\widehat c_\gamma Z\big)\ge\frac1d,\label{eq:c2}\\
 &\theta_\gamma+X=\gamma+c_\gamma Z-c_\gamma^dZ^d\quad\text{in }\OO_{1/d}.\label{eq:c3}
\end{align}
The left side of \eqref{eq:c3} is the parameter $x_\gamma$.
For $\sigma\in\Iw$ the same formula holds with $Z$ replaced by $\sigma Z$ and $x_\gamma$ by $\sigma x_\gamma$.
If $\sigma x_{\gamma_0}\ne x_{\gamma_0}$, then $v(\sigma Z-Z)=1/(D-1)$.
\end{lemma}

\begin{proof}
For \eqref{eq:c1}, write $c=\theta_\gamma+X$.
By $A_{i+1}=A_i^d+c$ we get
\[
 \Psi(c)=A_{s+m}(c)-\zeta A_s(c)=\big(A_{s+m-1}(c)^d-A_{s-1}(c)^d\big)+\lambda A_s(c).
\]
Put $\Lambda=A_{s+m-1}(c)-A_{s-1}(c)$ and $A_*=A_{s-1}(c)$.
Then $(A_*+\Lambda)^d-A_*^d=\Lambda^d+\sum_{0<k<d}\binom dkA_*^{d-k}\Lambda^k$.
Modulo $\lambda$, as polynomials in $X$, we have $\Lambda=A_m(X)^{D/d}$, by additivity and $A_{s+m-1}(\gamma)=A_{s-1}(\gamma)$.
Hence $v(\Lambda)=1/d$ and $v(\Lambda-X^{D/d})\ge1$.
The mixed terms have valuation at least $v(p)+1/d\ge1+1/d$.
Also $\Lambda^d=X^D+(\text{valuation}\ge2)$, since the error in $\Lambda$ has valuation at least one and all mixed terms carry a factor $p$.
Next $Z_\gamma=X+E'$ with $v(E')\ge d/D$, so $Z_\gamma^D=X^D+(\text{valuation}\ge2)$: the pure error has valuation at least $d\ge2$, and every mixed term has valuation at least $v(p)+1\ge2$.
Finally $\lambda A_s(c)=\lambda(A_s(\theta_\gamma)+Z_\gamma)$.
Since $\Psi(c)=0$ this gives \eqref{eq:c1}.

For \eqref{eq:c2} put $E=Z_\gamma-\widehat c_\gamma Z$.
Since $v(Z_\gamma)=v(Z)=1/D$ and $\widehat c_\gamma^D=\widehat c_\gamma$, we have $E^D\equiv Z_\gamma^D-\widehat c_\gamma Z^D$ modulo elements of valuation at least $2$.
The mixed terms carry a factor $p$ and have valuation at least $v(p)+1$.
For $p=2$ the sign of the last term changes it by $2\widehat c_\gamma Z^D$, which also has valuation at least $2$.
Using \eqref{eq:c1} for $\gamma$ and for $\gamma_0$,
\[
 E^D+\lambda E\equiv-\lambda\big(A_s(\theta_\gamma)-\widehat c_\gamma A_s(\theta_{\gamma_0})\big)
\]
modulo valuation $1+1/d$.
The bracket is divisible by $\lambda$, since it reduces to $C_\gamma-c_\gamma C_{\gamma_0}=0$.
So $v(E^D+\lambda E)\ge1+1/d$.
Suppose $v(E)<1/d$.
If $Dv(E)\ne1+v(E)$, then $v(E^D+\lambda E)=\min(Dv(E),1+v(E))<1+1/d$, a contradiction.
So $Dv(E)=1+v(E)$ and $v(E)=1/(D-1)$.
Then $E/\lambda^{1/(D-1)}$ is a unit.
But $E$ is fixed by $T$, while $T$ multiplies $\lambda^{1/(D-1)}$ by a primitive $(D-1)$-st root of unity, whose reduction is not one.
Since $T$ acts trivially on $\Bbbk$, the unit $E/\lambda^{1/(D-1)}$ has the reduction multiplied by a scalar different from one.
This is impossible.
So $v(E)\ge1/d$.

For \eqref{eq:c3}, note that $Z_\gamma-Z_\gamma^d\equiv X-X^D\bmod\lambda$ because the reduction of $Z_\gamma$ is $A_s(X)$ and $A_s(X)-A_s(X)^d=X-X^D$.
In $\OO_{1/d}$ we have $X^D=0$, since $v(X^D)=1$.
So $X=Z_\gamma-Z_\gamma^d$.
By \eqref{eq:c2}, $Z_\gamma=\widehat c_\gamma Z$ in $\OO_{1/d}$, and $Z_\gamma^d=c_\gamma^dZ^d$.
Also $\theta_\gamma=\gamma$ in $\OO_{1/d}$.
This is \eqref{eq:c3}.
The elements of $\Iw$ preserve valuations and fix $\Bbbk$, so they act on $\OO_{1/d}$.
Applying $\sigma$ to \eqref{eq:c3} gives the second statement.
Finally $\sigma Z-Z=A_s(\sigma x_{\gamma_0})-A_s(x_{\gamma_0})$.
Both arguments have the same reduction, and their difference has valuation $1/(D-1)$ by Lemma~\ref{lem:normal}(c).
By \eqref{eq:dq} the quotient is a unit.
\end{proof}

\subsection{Independence inside two classes}
Fix a pair $(a,b)$ from Lemma~\ref{lem:sieve}, and put $q=d^a$ and $r=d^b$.
Fix a class $\mathcal C$ of $\Gamma_a$ and a class $\mathcal C'$ of $\Gamma_b$, with reference elements.
Index the members of $\mathcal C$ by $i$, with residues $\alpha_i$ and scalars $\varkappa_i=c_{\alpha_i}$ as in Lemma~\ref{lem:groupsize}, fixed roots $x_i$, and reference coordinate $S$ with $v(S)=1/q$.
Index the members of $\mathcal C'$ by $j$, with residues $\beta_j$, scalars $\varkappa_j'$, fixed roots $y_j$, and reference coordinate $Z$ with $v(Z)=1/r$.
The clusters are $\mathcal X_i$ and $\mathcal Y_j$.
Since the preperiods $a+1\ne b+1$ and the periods $n\ne\ell$ differ, every difference $x-y$ with $x\in\mathcal X_i$ and $y\in\mathcal Y_j$ is a unit of $\PCFs_N$ by Lemma~\ref{lem:units}(b), so it lies in $U_N$.

In the permutation module of a cluster take the vector $e^0_x=e_x-|\mathcal X|^{-1}\sum_{x'\in\mathcal X}e_{x'}$, which lies in $\aug(\mathcal X)$.
Put
\[
 \Xi_{ij}=\Phi_{\mathcal X_i,\mathcal Y_j}\big(e^0_{x_i}\otimes e^0_{y_j}\big)\in U_N\otimes\Q.
\]
They are defined over $\Q$.
They are fixed by $T$, since $T$ fixes $x_i$ and $y_j$, and it permutes the elements of each cluster.

\begin{proposition}\label{prop:indep}
The vectors $\Xi_{ij}$ are linearly independent over $\Q$ in $U_N\otimes\Q$.
\end{proposition}

\begin{proof}
\emph{Choice of two translations.}
We first find two elements of wild inertia that move the first side and the second side separately.
By Lemma~\ref{lem:direct} the spaces $V_{\mathcal X_0}$ and $V_{\mathcal Y_0}$ of the reference clusters are in direct sum.
A homomorphism from $\Iw$ to a finite elementary abelian $p$-group is onto if and only if its dual map is injective.
The dual map of $(\delta_{\mathcal X_0},\delta_{\mathcal Y_0}):\Iw\to\F_q\times\F_r$ sends a pair $(\psi,\psi')$ to $\psi\circ\delta_{\mathcal X_0}+\psi'\circ\delta_{\mathcal Y_0}$.
This is injective, because each $\delta$ is onto and the sum $V_{\mathcal X_0}+V_{\mathcal Y_0}$ is direct.
So $(\delta_{\mathcal X_0},\delta_{\mathcal Y_0})$ is onto.
Choose $\sigma,\tau\in\Iw$ with $\sigma x_0\ne x_0$, $\delta_{\mathcal Y_0}(\sigma)=0$, $\tau y_0\ne y_0$ and $\delta_{\mathcal X_0}(\tau)=0$.
In a class all clusters have the same space $V$, so the same kernel of $\delta$.
Hence $\sigma$ acts on each cluster $\mathcal Y_j$ as the identity and on each $\mathcal X_i$ by a nonzero translation, and symmetrically for $\tau$.
Put $\varsigma_\sigma=\sigma S-S$ and $\varsigma_\tau=\tau Z-Z$.
By Lemma~\ref{lem:coord}, $v(\varsigma_\sigma)=1/(q-1)$ and $v(\varsigma_\tau)=1/(r-1)$.

\emph{A dependence gives a torsion product.}
Suppose that $\sum\nu_{ij}\Xi_{ij}=0$ with $\nu_{ij}\in\Q$ not all zero.
After clearing denominators and dividing by the common divisor, we may take integers $\nu_{ij}$ with greatest common divisor one.
Then some $\nu_{ij}$ is not divisible by $p$.
Explicitly,
\[
 \Xi_{ij}=[x_i-y_j]-\frac1r\sum_{y\in\mathcal Y_j}[x_i-y]-\frac1q\sum_{x\in\mathcal X_i}[x-y_j]+\frac1{qr}\sum_{x\in\mathcal X_i,\,y\in\mathcal Y_j}[x-y].
\]
So $qr\sum\nu_{ij}\Xi_{ij}$ is the class of a unit of $U_N$, and it vanishes in $U_N\otimes\Q$.
Hence that unit is torsion.
The element $(\sigma-1)(\tau-1)$ of the group ring of $\Iw$ acts on $U_N$, and it maps torsion to torsion.
The element $\tau-1$ kills every sum over $\mathcal Y_j$, since $\tau$ permutes $\mathcal Y_j$ and fixes $x_i$.
The element $\sigma-1$ kills every sum over $\mathcal X_i$.
So only the first term of $\Xi_{ij}$ survives, and
\[
 (\sigma-1)(\tau-1)[x_i-y_j]=[\sigma x_i-\tau y_j]-[\sigma x_i-y_j]-[x_i-\tau y_j]+[x_i-y_j].
\]
Here we used that $\sigma$ fixes $\tau y_j$, which lies in $\mathcal Y_j$.
Hence the number $H^{qr}$ is a root of unity, where
\[
 H=\prod_{i,j}H_{ij}^{\nu_{ij}},\qquad
 H_{ij}=\frac{(x_i-y_j)(\sigma x_i-\tau y_j)}{(x_i-\tau y_j)(\sigma x_i-y_j)}.
\]
So $H$ is a root of unity.

\emph{Expansion of $H$.}
We now expand $H-1$ to first order in $\varsigma_\sigma$.
Work in $\OO_{2/q}$.
Note $2/q<1/d$, so Lemma~\ref{lem:coord} applies.
Products of two elements of valuation at least $1/q$ vanish.
By \eqref{eq:c3} and $v(S)=1/q$ we get $x_i=\alpha_i+\varkappa_iS$, since $S^d=0$ for $d\ge2$.
Applying $\sigma$ gives $\sigma x_i=x_i+\varkappa_i\varsigma_\sigma$.
The element $\tau$ fixes $x_i$, and $\sigma$ fixes $y_j$.
By \eqref{eq:c3} applied to the second class,
\[
 y_j=\beta_j+\varkappa_j'Z-\varkappa_j'^{\,d}Z^d,\qquad \tau y_j=\beta_j+\varkappa_j'(Z+\varsigma_\tau)-\varkappa_j'^{\,d}(Z+\varsigma_\tau)^d.
\]
Put
\[
 \Upsilon_{ij}(z)=\alpha_i-\beta_j-\varkappa_j'z+\varkappa_j'^{\,d}z^d\in\Bbbk[z].
\]
Then $x_i-y_j=\Upsilon_{ij}(Z)+\varkappa_iS$, and the other three differences are $\Upsilon_{ij}(Z+\varsigma_\tau)+\varkappa_iS$, $\Upsilon_{ij}(Z+\varsigma_\tau)+\varkappa_i(S+\varsigma_\sigma)$ and $\Upsilon_{ij}(Z)+\varkappa_i(S+\varsigma_\sigma)$.
Since $n\ne\ell$ the residues $\alpha_i\ne\beta_j$, so $\Upsilon_{ij}(0)\ne0$ and all these differences are units.
Expanding to first order in $S$ and $\varsigma_\sigma$,
\[
 H_{ij}=1+\varkappa_i\varsigma_\sigma\Big(\frac1{\Upsilon_{ij}(Z+\varsigma_\tau)}-\frac1{\Upsilon_{ij}(Z)}\Big).
\]
Hence in $\OO_{2/q}$, which has characteristic $p$,
\begin{equation}\label{eq:rect}
 H-1=\varsigma_\sigma\big(\mathcal R(Z+\varsigma_\tau)-\mathcal R(Z)\big),\qquad \mathcal R(z)=\sum_{i,j}\frac{\overline{\nu}_{ij}\varkappa_i}{\Upsilon_{ij}(z)}\in\Bbbk(z).
\end{equation}

\emph{The poles are separate.}
We show that the rational function $\mathcal R$ is not constant.
The polynomial $\Upsilon_{ij}$ has degree $d$ and derivative $-\varkappa_j'$, which is nonzero because $\varkappa_j'$ is a unit.
So its $d$ roots are simple.
Write $\alpha_i=\tilde\alpha_i-\tilde\alpha_i^{\,d}$ with $\tilde\alpha_i\in\F_{d^n}$, and $\beta_j=\tilde\beta_j-\tilde\beta_j^{\,d}$ with $\tilde\beta_j\in\F_{d^\ell}$.
This is possible since $\alpha_i$ and $\beta_j$ have trace zero, and the kernel of $x\mapsto x-x^d$ is $\F_d$.
A root $z$ of $\Upsilon_{ij}$ satisfies $\varkappa_j'z=\tilde\alpha_i-\tilde\beta_j+t$ for some $t\in\F_d$.
Suppose $z$ is also a root of $\Upsilon_{i'j'}$, so $\varkappa'_{j'}z=\tilde\alpha_{i'}-\tilde\beta_{j'}+t'$.
Put $\varpi=\varkappa'_{j'}/\varkappa'_j$.
Since $\varkappa_j',\varkappa'_{j'}\in\F_{d^{g_b}}^\times\subset\F_{d^\ell}^\times$, we get
\[
 \tilde\alpha_{i'}-\varpi\tilde\alpha_i\in\F_{d^\ell}.
\]
Now $\tilde\alpha_i\notin\F_d$, since $\alpha_i\ne0$.
Extend $1,\tilde\alpha_i$ to an $\F_d$-basis of $\F_{d^n}$.
Since $(n,\ell)=1$ the compositum of $\F_{d^n}$ and $\F_{d^\ell}$ has degree $n\ell$ over $\F_d$, so this basis stays linearly independent over $\F_{d^\ell}$.
Expand $\tilde\alpha_{i'}$ in the basis.
Comparing the coefficients of $\tilde\alpha_i$ and of the other basis elements gives $\varpi\in\F_d^\times$ and $\tilde\alpha_{i'}-\varpi\tilde\alpha_i\in\F_d$.
So $\alpha_{i'}=\varpi\alpha_i$.
From the equations of the roots, $\alpha_{i'}-\beta_{j'}=\varpi(\alpha_i-\beta_j)$, hence $\beta_{j'}=\varpi\beta_j$.
The residues in each $\Gamma_s$ are representatives of the orbits of $\F_d^\times$.
So $i'=i$ and $j'=j$.
The roots of different $\Upsilon_{ij}$ are therefore disjoint.
Some $\overline\nu_{ij}\ne0$, and $\varkappa_i\ne0$.
So $\mathcal R$ has a pole at a root of $\Upsilon_{ij}$ and is not constant.

\emph{The first Taylor term.}
We now bound the depth of the finite difference of $\mathcal R$.
Let $k_0\ge1$ be the order of vanishing at zero of $\mathcal R-\mathcal R(0)$.
Write $\mathcal R=\mathcal P/\prod\Upsilon_{ij}$ with polynomial $\mathcal P$ of degree less than $d\cdot\#\{(i,j)\}$.
The numerator of $\mathcal R-\mathcal R(0)$ is a nonzero polynomial of degree at most $d\cdot\#\{(i,j)\}$.
By Lemma~\ref{lem:groupsize} the number of pairs is less than $d^{2g_a+2g_b}\le d^{M/16}$, since $g_a,g_b\le M/64$.
So
\begin{equation}\label{eq:k0}
 1\le k_0\le d^{1+M/16}<\frac r{4q}.
\end{equation}
The last inequality holds because $r/q=d^{b-a}>d^{M/4}$ and $M\ge10^{10}$.
Write $\mathcal R(z)-\mathcal R(0)=\sum_{k\ge k_0}\rho_kz^k$ with $\rho_{k_0}\ne0$ for the Taylor series at zero.
The denominator of $\mathcal R$ is a unit power series, and $Z$, $Z+\varsigma_\tau$ are nilpotent in $\OO_{2/q}$.
So $\mathcal R(Z)$ and $\mathcal R(Z+\varsigma_\tau)$ are given by this series, which is a finite sum there.
In $(Z+\varsigma_\tau)^{k_0}-Z^{k_0}=\sum_{j=1}^{k_0}\binom{k_0}jZ^{k_0-j}\varsigma_\tau^{\,j}$ the term $j$ has valuation $k_0/r+j/(r(r-1))$.
These valuations are distinct, and the term $j=k_0$ has coefficient one.
They are all less than $(k_0+1)/r$, because $k_0<r-1$.
Terms from $k>k_0$ have valuation at least $(k_0+1)/r$.
So the lowest term is unique, and
\[
 v\big(\mathcal R(Z+\varsigma_\tau)-\mathcal R(Z)\big)\le\frac{k_0}{r-1}<\frac1{2q}.
\]
By \eqref{eq:rect} and $v(\varsigma_\sigma)=1/(q-1)$,
\begin{equation}\label{eq:depth}
 \frac1q<\frac1{q-1}\le v(H-1)\le\frac1{q-1}+\frac{k_0}{r-1}<\frac1{q-1}+\frac1{2q}<\frac2q .
\end{equation}
The last inequality holds since $q>3$.
In particular $v(H-1)<2/q$, so \eqref{eq:rect}, an identity in $\OO_{2/q}$, determines the valuation of $H-1$.

\emph{The contradiction.}
Since $H$ is a root of unity and $v(H-1)>0$, Lemma~\ref{lem:roots} gives $v(H-1)=p^{u-i}$ for some $i\ge1$.
Such a number is an integer, or it is $1/p^j$ with $j\ge1$.
The open interval $(1/q,2/q)$ contains no such value.
Indeed, an integer is at least one, and $1/p^j\in(1/q,2/q)$ would need $p^j\in(q/2,q)$, which contains no power of $p$ because $q$ is a power of $p$.
This contradicts \eqref{eq:depth}.
So the $\Xi_{ij}$ are independent.
\end{proof}

\begin{remark}\label{rem:open}
Both ends of the interval in \eqref{eq:depth} are depths of roots of unity.
The number $1/q$ is $1/p^s$.
For $p=2$ the number $2/q$ is $1/p^{s-1}$.
So the interval must be open, and the strict inequality $v(H-1)<2/q$ is used at $p=2$.
The bound for $k_0$ leaves room: $v(H-1)$ stays below $1/(q-1)+1/(2q)$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:pp}}
For $N\le10^{10}$ the theorem was proved above.
Let $N\ge10^{10}+1$.
Let $(a,b)$ be a pair of Lemma~\ref{lem:sieve}, let $\mathcal C$ be a class of $\Gamma_a$, and let $\mathcal C'$ be a class of $\Gamma_b$.
By Proposition~\ref{prop:indep} the vectors $\Xi_{ij}$ are independent over $\Q$.
Hence they are independent over $\C$ in $U_N\otimes\C$.
They lie in $\mathcal W(\mathcal C,\mathcal C')^T$.
So $\dim\mathcal W(\mathcal C,\mathcal C')^T\ge|\mathcal C||\mathcal C'|$.
Here $J=\lcm(q-1,r-1)=(q-1)(r-1)/(d-1)$ since $\gcd(d^a-1,d^b-1)=d-1$.
By Proposition~\ref{prop:weights}(b),
\[
 \dim\mathcal W(\mathcal C,\mathcal C')\ge J\,|\mathcal C||\mathcal C'|.
\]
Let $\mathsf F$ be the set of all classes of all $\Gamma_s$ for the indices $s$ that occur.
Two classes of one index have different spaces $V$ by construction.
Classes of different indices have different degrees.
Let $\mathsf R$ be the set of pairs of classes $\{\mathcal C,\mathcal C'\}$ with $\mathcal C\subset\Gamma_a$ and $\mathcal C'\subset\Gamma_b$ for a pair $(a,b)$ of the sieve.
All differences are in $U_N$, and the pairs have different degrees.
By Proposition~\ref{prop:weights}(d) the spaces $\mathcal W(\mathcal C,\mathcal C')$ over $\mathsf R$ form a direct sum inside $U_N\otimes\C$.
Summing over the classes, for one pair $(a,b)$ we get at least $J|\Gamma_a||\Gamma_b|$.
Now Lemma~\ref{lem:reps} gives
\[
 |\Gamma_a||\Gamma_b|\ge\frac{d^{n-1}}{2(d-1)}\frac{d^{\ell-1}}{2(d-1)}=\frac{d^{n+\ell-2}}{4(d-1)^2},\qquad
 J\ge\frac{d^{a+b}}{4(d-1)},
\]
since $q-1\ge q/2$ and $r-1\ge r/2$.
With $n+\ell+a+b=2M=2N-2$ one pair contributes at least
\[
 \frac{d^{2N-4}}{16(d-1)^3}=\frac{d^{2N}}{16d^4(d-1)^3}.
\]
There are at least $M^2/1024$ pairs, and $M\ge N/2$.
Therefore
\[
 \rk U_N\ge\frac{M^2}{1024}\cdot\frac{d^{2N}}{16d^4(d-1)^3}\ge\frac{N^2d^{2N}}{2^{16}d^4(d-1)^3}.\qed
\]

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{The upper bound}
A parameter of $\PCFs_N$ is a root of $A_{m+n}-A_m$ for a portrait $(m,n)$ with $k=m+n\le N$, where $m\in\{0\}\cup\{2,\dots,k-1\}$ and $n\ge1$.
For $m=0$ the polynomial is $A_n$.
In all cases it has degree $d^{k-1}$.
For each $k\ge2$ there are $k-1$ such portraits, and for $k=1$ only $c=0$.
Hence
\[
 |\PCFs_N|\le1+\sum_{j=1}^{N-1}jd^j<1+(N-1)\frac{d^N}{d-1}\le\frac{Nd^N}{d-1},
\]
using $\sum_{j\le M}jd^j\le M\sum_{j\le M}d^j<Md^{M+1}/(d-1)$ and $d^N\ge d-1$.
Every generator of $G_N$ other than $-1$ is a difference of two elements of $\PCFs_N$.
So the rank of $G_N$ is at most $\binom{|\PCFs_N|}2<\frac12\big(Nd^N/(d-1)\big)^2\le N^2d^{2N}$, even if none of the differences is required to be a unit.
Since $U_N\subseteq G_N$, this is the upper bound in both parts of Theorem~\ref{thm:main}.

\subsection{Small values of \texorpdfstring{$N$}{N}}
\begin{lemma}\label{lem:small}
For every $d\ge2$ and $N\ge3$ we have $\rk U_N\ge1$.
\end{lemma}

\begin{proof}
The rank of $U_N$ does not decrease with $N$, since $\PCFs_N\subseteq\PCFs_{N+1}$.
So it suffices to take $N=3$.
For $p\mid d$ we have $A_3'\equiv1\bmod p$, so $A_3$ is separable modulo $p$ and has $d^2$ distinct roots.
One is $c=0$, and the others are the centers of period three.
Suppose that a center $c$ of period three is a root of unity.
Then $|c|=1$, and $A_3(c)=0$ gives $|A_2(c)|^d=|c|=1$.
Since $A_2=c(1+c^{d-1})$, we get $|1+c^{d-1}|=1$.
A complex number $u$ with $|u|=|1+u|=1$ is a primitive cube root of unity.
So $c^{d-1}$ takes one of two values, and $c$ takes at most $2(d-1)$ values.
Since $d^2-1>2(d-1)$, some center $c$ of period three is not a root of unity.
It lies in $\PCFs_3$, and $c=c-0$ is a unit by Lemma~\ref{lem:units}(a).
\end{proof}

\subsection{Assembly}
The upper bound is proved above.
Part (a) of Theorem~\ref{thm:main} is the lower bound of Theorem~\ref{thm:first}(C) together with the upper bound.
Part (b) is Theorem~\ref{thm:pp} together with the upper bound.
For every $d$ the two sides of (a) give $d^{2N-15}/2\le\rk U_N\le N^2d^{2N}$.
So $\rk U_N=d^{2N+O(\log N)}$ and $(\rk U_N)^{1/N}\to d^2$.\qed

\begin{remark}\label{rem:constants}
The proofs give the following constants.
For every $d\ge2$ and $N\ge3$ we have $d^{2N-15}/2\le\rk U_N\le N^2d^{2N}$, so $d^{2N}\le2d^{15}\rk U_N$ in (a).
For a prime power $d$ we have $\rk U_N\ge\kappa_dN^2d^{2N}$ with $\kappa_d$ as in Theorem~\ref{thm:pp}.
So the constant in (b) may be taken to be $\max\{\kappa_d^{-1},1\}$.
We do not try to optimize these constants.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:prop}]
We take $c_d=\kappa_d$.
The number of pairs is at most $|\PCFs_N|^2/2<N^2d^{2N}$ by the count above.
It is at least $\rk G_N\ge\rk U_N\ge\kappa_dN^2d^{2N}$ by Theorem~\ref{thm:pp}, since $G_N$ is generated by $-1$ and one element for each pair.
Every lower bound in Theorems~\ref{thm:first} and~\ref{thm:pp} is a lower bound for the dimension of a subspace of $U_N\otimes\C$ that is spanned by classes $[x-y]$ of unit differences.
The dimension of the $\C$-span of rational vectors equals the dimension of their $\Q$-span.
So the unit differences contain at least $\kappa_dN^2d^{2N}$ elements that are independent in $U_N\otimes\Q$, which means that they are multiplicatively independent modulo torsion.
Two such elements cannot come from the same pair, since $x-y$ and $y-x$ differ by $-1$.
\end{proof}

\begin{remark}\label{rem:group}
The proof shows more.
The lower bounds hold for the subgroup of $U_N$ generated by the unit differences $x-y$ with $x$ and $y$ in the clusters used above.
Hence they hold for every group between this subgroup and $G_N$, for example for $G_N$ itself and for the group generated by all unit differences.
The same is true of the proof of Theorem~\ref{thm:main}(b).
\end{remark}

\section{Composite degree: what remains}\label{sec:composite}
For prime power $d$ the two bounds of Theorem~\ref{thm:main} agree up to a constant.
For composite $d$ they agree up to the factor $N^2$.
The first layer of the proof gives $d^{2N}$ for every $d$, because the clusters of Lemma~\ref{lem:compcluster} exist for every period $n$.
What is missing for composite $d$ is the factor $N^2$, which counts pairs of portraits at the top level.
For prime power $d$ the sieve of Lemma~\ref{lem:sieve} shows that about $N^2$ pairs of portraits contribute independently.
For composite $d$ one needs clusters at order $N^2$ pairs of portraits.
This section explains why the construction of Section~\ref{sec:param} cannot supply them, and where the method stops.

\subsection{A count of points}
The clusters of Lemma~\ref{lem:compcluster} sit at preperiod-two residues.
These residues are too few.
For a fixed label $\xi$, period $n$ and index $a$, the polynomial $A_{a+n}-\zeta A_a$ has degree $d^{a+n-1}$.
The clusters of Lemma~\ref{lem:compcluster} contain only at most $d^n\cdot Q^{a-1}$ of its roots, since there are at most $d^n$ residues and each carries $Q^{a-1}$ parameters.
This is a fraction $(Q/d)^{a-1}$.

\begin{proposition}\label{prop:count}
Let $d$ be not a prime power.
The number of parameters in $\PCFs_N$ that lie in a cluster of Lemma~\ref{lem:compcluster}, for the fixed $\zeta$ and any choice of $\xi$, $n\ge2$ and $a\ge3$, is $O_d(d^N)$.
\end{proposition}

\begin{proof}
A cluster with orbit of $N'\le N$ points has $a+n+1=N'$.
For fixed $\xi$, $a$ and $n$ the number of parameters is at most $d^nQ^{a-1}$.
There are $h-1$ choices of $\xi$.
Summing over $n\le N-a-1$ gives at most $2d^{N-a-1}Q^{a-1}=2d^{N-2}(Q/d)^{a-1}$ for each $a$.
Since $Q/d\le1/2$ the sum over $a\ge3$ is at most $d^{N-2}(Q/d)^2$ times a constant.
\end{proof}

So all differences among these parameters number $O_d(d^{2N})$.
The construction of Section~\ref{sec:param} cannot give a rank larger than $O_d(d^{2N})$.
This is the exact sense in which the factor $N^2$ is lost.
The statement concerns this construction only.
It does not say that the rank is smaller than $N^2d^{2N}$.

\subsection{Centers and the tame layer}
At a center the normal form fails.
Let $\gamma\in\mathcal E_m$ be a center of exact period $m$ in characteristic $p$, where $d=Qh$.
Put $e_s=\operatorname{ord}_\gamma(A_{s+m}-A_s)$.
This is the degree of the factor of $A_{s+m}-\zeta A_s$ that reduces to a power of $X$.

\begin{proposition}\label{prop:order}
We have $e_1=d$ and
\[
 e_s=hQ^s+(h-1)\sum_{\substack{1\le j<s\\ m\mid j}}Q^{s-j}.
\]
In particular $e_s=hQ^s$ for $1\le s\le m$, and this is not a power of $p$ when $h>1$.
\end{proposition}

\begin{proof}
Since $A_m(\gamma)=0$ we have $A_{j+m}(\gamma)=A_j(\gamma)$ for all $j$.
Also $A_m'=1$, so $A_{m+1}-A_1=A_m^d$ vanishes to order $d=hQ$.
In characteristic $p$ we have $\Delta_{k+1}=(\Delta_kS_k)^Q$ with $S_k=\sum_{i<h}A_{k+m}^iA_k^{h-1-i}$, as in the proof of Lemma~\ref{lem:compcluster}.
If $m\nmid k$ then $A_{k+m}(\gamma)=A_k(\gamma)=y\ne0$, so $S_k(\gamma)=hy^{h-1}\ne0$ and $e_{k+1}=Qe_k$.
If $m\mid k$ then $A_k$ and $A_{k+m}$ both vanish simply at $\gamma$ with the same first Taylor coefficient, since both have derivative one.
So $S_k$ vanishes to order $h-1$, and $e_{k+1}=Q(e_k+h-1)$.
Solving the recursion gives the formula.
\end{proof}

For example, take $d=6$, $p=3$, $m=2$ and $s=3$.
Then $e_3=57$, and not $54$, because $A_2$ returns to zero at $j=2$.
When $h>1$ the Hensel factor of $A_{s+m}-\zeta A_s$ near a center, for $1\le s<m$, has degree $hQ^s$.
This is not a power of $p$, so it is not of the form \eqref{eq:F}.
The factor carries a tame layer of degree prime to $p$ under the wild layer.
We have no normal form for it, and Section~\ref{sec:clusters} does not apply.
At a residue of larger preperiod the reduced orders depend on the portrait, and we have neither a count of the residues nor a normal form of the factor.
The linear coefficient argument of Lemma~\ref{lem:compcluster} needs the iterates $A_{a+n-1}$ and $A_{a-1}$ to agree at the lift.
At a residue of preperiod $t$ with a label different from one this fails for $a=t$.

\subsection{Additivity}
The second obstruction is in the third layer.
The common coordinate of Lemma~\ref{lem:coord} and the separation of poles in Proposition~\ref{prop:indep} use that $A_s$ is additive modulo $p$.
They use also that the reductions of centers are the trace-zero elements of $\F_{d^m}$.
For composite $d$ the polynomials $A_i$ are not additive modulo $p$.
So these two steps do not transfer, and a transfer needs a new argument.

\subsection{What the method does and does not use}
The argument of this paper uses the local action of inertia at $p\mid d$ and nothing else.
It uses no information on the Galois groups of Misiurewicz polynomials.
So a proof of the factor $N^2$ for composite $d$ needs either a normal form for the clusters with a tame layer, or a different supply of clusters of $p$-power degree at many portraits.
\vspace{1ex}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}